\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Kloosterman fractions with weights on linear forms and primes in a fixed residue class},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\wh}{\widehat}
\newcommand{\B}{\mathcal B}
\newcommand{\cH}{\mathcal H}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Kl}{\mathrm{Kl}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\ov}{\overline}
\newcommand{\cB}{\mathcal B}
\newcommand{\cR}{\mathcal R}
\newcommand{\wt}{\widetilde}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\T}{\mathbb T}
\newcommand{\hc}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\les}{\mathrel{\ll_{\!o}}}
\newcommand{\ph}{\varphi}
\newcommand{\Gowers}{\mathrm U}
\newcommand{\cc}{\mathcal C}
\newcommand{\cond}{\operatorname{cond}}
\DeclareMathOperator{\lcm}{lcm}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\Large\bfseries Kloosterman fractions with weights on linear forms\\[3pt]
and primes in a fixed residue class\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $q,n$ run through coprime integers in $(Y,2Y]$.
We prove a power saving for the sum of $e(k\bar n/q)$
against a product of an arbitrary fixed number of bounded
weights on integral linear forms in $q,n$. Here $\bar n$ is
the inverse of $n$ modulo $q$ and $k$ is a common nonzero
integer. For $r$ forms the bound is $O_r(Y^{2-\rho})$
with $\rho=1/(7\cdot4^r)$, for $|k|\le Y^{2-5\rho/2}$ and
coefficients of modulus at most $Y^{1/12}$.

For every fixed integer $a\ne0$ and every $A>0$ we obtain
\[
  \sum_{\substack{q\le x^{1/2+10^{-17}}\\(q,a)=1}}
     \max_{2\le y\le x}
     \left|\pi(y;q,a)-\frac{\pi(y)}{\varphi(q)}\right|
                 \ll_{a,A} x(\log x)^{-A}.
\]
The moduli have no factorization restriction.
The estimate for fractions reduces the central products
to uniformity of order three and also evaluates the rational
phases of a model for a convolution. We prove the required
bilinear uniformity estimate by splitting the eight frequency
variables of a cube into two affine bases and testing one face
for rational approximation.
\end{abstract}
\tableofcontents
\clearpage
\section{Which weights can a modular inverse carry?}\label{sec:question}

Let $Y<q,n\le 2Y$ and $(q,n)=1$. The inverse $\bar n$ of
$n$ modulo $q$ determines a point $\bar n/q$ on the circle.
Suppose one is allowed to give weights to $q$ and $n$, then
also to $n+q$ and $2n-3q$. Does the inverse still have small
correlation with the product of the four weights?

Write $e(t)=\exp(2\pi i t)$, $e_q(t)=e(t/q)$, and
$u\sim U$ for $U<u\le2U$. A function is $1$-bounded if its
modulus is at most one. For a positive integer $r$ put
\[
                        \rho_r=\frac{1}{7\cdot 4^r}.
\]

\begin{thm}\label{th:inverse}
Let $l_1,\ldots,l_r$ be nonzero integral linear forms in two
variables, with coefficients of modulus at most $Y^{1/12}$.
For $1$-bounded functions $f_i$ on $\Z$ and an integer
$1\le |k|\le Y^{2-5\rho_r/2}$ we have
\begin{equation}\label{eq:inverse}
 \abs{\sum_{\substack{q,n\sim Y\\(q,n)=1}}
        e_q(k\bar n)\prod_{i=1}^r f_i(l_i(q,n))}
                   \ll_r Y^{2-\rho_r}.
\end{equation}
One may restrict the sum to any convex region of the plane.
\end{thm}

For the four weights in the question the saving in the exponent
is $1/1792$. For instance take the four functions to be
indicators of arbitrary sets. The same bound on the exponential
sum then holds after requiring membership in the four sets
simultaneously. The forms may depend on $Y$. There is no condition
on the angles between them. The numerator $k$ is common to the
sum. Section~\ref{sec:inverse} gives a version with congruences
and proves the theorem.

For two coordinate weights the classical problem concerns
bilinear forms with Kloosterman fractions
\cite{DFIfr,BC,DRZ,PascadiFractions}. Much larger savings are
available for this pair of directions. For example, for fixed
$k$ the bound of Pascadi \cite[Theorem~1.1]{PascadiFractions}
saves $1/12-o(1)$ in the exponent for these lengths.
For estimates with an average over the numerator or with
shorter ranges see also \cite{WrightI,WrightII,Arzeno}.
A third weight of the shape $f(n+q)$ is an obstruction to
direct use of the bilinear bounds. Separating this factor by
Fourier expansion can cost a square root of the length.
Our estimate in \cite[Theorem~2.1]{Stepwise} allows a numerator
depending on the modulus in a problem with shifted weights,
where the weight at $n+jq$ is built from an average of
products of translated functions. Here the weights on all
the specified forms are arbitrary.

\subsect{Application to primes}
Write $\pi(y;q,a)$ for the number of primes up to $y$
congruent to $a$ modulo $q$ and $\psi(y;q,a)$ for the
corresponding sum of the von Mangoldt function.

\begin{thm}\label{th:primes}
Put $\eta=10^{-17}$. For every fixed integer $a\ne0$, every
$A>0$ and $x\ge3$ we have
\begin{equation}\label{eq:bv}
 \sum_{\substack{q\le x^{1/2+\eta}\\(q,a)=1}}
 \max_{2\le y\le x}
 \abs{\pi(y;q,a)-\frac{\pi(y)}{\ph(q)}}
                         \ll_{a,A} x(\log x)^{-A}.
\end{equation}
The same bound holds with $\psi(y;q,a)-y/\ph(q)$ inside
the absolute value.
\end{thm}

The maximum is over the endpoint. The conjecture of Elliott
and Halberstam \cite{EH} would also allow a maximum over the
reduced classes for each modulus and any fixed exponent below
one. The constant in \eqref{eq:bv} can be ineffective through
Siegel--Walfisz. The value of $\eta$ concerns the asymptotic
range.

The Bombieri--Vinogradov theorem \cite{Bomb,Vino} gives
arbitrary logarithmic savings, with both maxima, up to
$\sqrt x/(\log x)^{B(A)}$. For a fixed class, work beyond the
square root includes Bombieri, Friedlander and Iwaniec
\cite{BFI,BFII,BFIII,BFIcorr} and Maynard \cite{MayI}.
The estimate recorded in \cite[Theorem A]{MayI} for all
moduli in a dyadic interval depends on how close its exponent
is to $1/2$. Larger levels with arbitrary logarithmic savings
are known with extra conditions on the moduli or their weights.
For the distinction between range and rate, see also the
estimate of Karalis and Cleveland \cite[Theorem~1.1(b)]{KC}
for $Q\le x^{1-\varepsilon}$. At a common endpoint $x$
they give an error $\ll\pi(x)(\log x)^{-1/2+\varepsilon}$
in the sum of absolute values over $q\sim Q$.

Starting from the qualitative gain in the first version of
\cite{Column}, Li \cite{LiFixed} obtained $2^{-2^{319}}$
and corrected a multiplicity count. We obtained $2^{-2^{52}}$
in \cite{Shears,Column}. The improvement here comes chiefly
from changing the order of uniformity in the central estimate.

\subsect{Where a fourth weight enters}
Consider a product of four primes of size $x^{1/4}$, grouped
into $mn$. For $q>\sqrt x$, fixing $n$ in $mn\equiv a\bmod q$
can leave at most a few possible $m$. Our first task is to
bound the entire count when a weight $F(m)$ is sufficiently
uniform. Three applications of Cauchy's inequality lead to
two integer columns $v,w$ with prescribed nonzero determinant
and four weights on linear forms of $v$. The possible $w$
are spaced at the scale of $v$ when $v$ is primitive. It
matters which translate of this progression meets the region.

For instance if $v=(q,n)^t$ and $\det(v,w)=-1$, then
$w_1/q=\bar n/q\bmod1$. Resolving the translate by Fourier
series brings in precisely \eqref{eq:inverse}. The new point
is to cancel all its nonzero modes while keeping the four
weights. In the zero mode we are left with four forms in
two variables. Three differencings suffice for these.
The earlier treatment in \cite[\S3]{Column} used a second
copy of all four forms and seven differencings.

For the other use of the inverse, take a rational phase
$e_d(hm)$ and open the progression by additive characters.
The nonzero frequencies now contain
\[
    e_q(aj\bar n)=e\left(\frac{a\ell w_1}{dq}\right)
                 e_d(ah w_1),\qquad \ell=dj-hq\ne0 .
\]
Choosing $w$ in a prescribed class modulo $d$ makes the last
factor periodic in $q,n$. The same estimate for complements
works even if $d$ and $q$ have a common factor. This is how
we evaluate the model which is subtracted from the convolution.

\subsect{The required uniformity}
For a finite abelian group $G$ use normalized averages and put
\begin{equation}\label{eq:gowers}
 \norm f_{\Gowers^j(G)}^{2^j}
  =\E_{x,h_1,\ldots,h_j\in G}
    \prod_{\omega\in\{0,1\}^j}
      \cc^{|\omega|} f(x+\omega\cdot h),
\end{equation}
where $\cc$ is conjugation. We use $U^3$ for the four forms.
To get this norm small for the difference between the
convolution and the model we use the following estimate
with a product as common spacing.
\begin{thm}\label{th:bil}
Fix $0<\gamma\le 1/2$ and $0<c\le\gamma/8$. Let
$MN=X$, $X^\gamma\le M\le N$, and let $p\asymp X$ be prime.
Take distinct $c_1,c_2,c_3\in\F_p$ and $1$-bounded functions
$f_i$ on $\F_p$, with $\min_i\norm{f_i}_{\Gowers^2}\le X^{-c}$.
Put $\eps=c/(2\cdot10^6)$. For any $1$-bounded sequences
$\alpha,\beta$ we have
\begin{equation}\label{eq:bil}
 \abs{\frac1{MN}\sum_{m\sim M,n\sim N}
    \alpha_m\beta_n\E_{x\in\F_p}\prod_{i=1}^3 f_i(x+c_i mn)}
       \ll X^{-\eps/8}.
\end{equation}
The constant can depend on $\gamma,c$ and the comparison
constants for $p$.
\end{thm}

This is a quantitative case of Pei's bilinear theorem
\cite[Theorem~1.2]{Pei}. We use his reduction to a window of
frequencies that moves with $m$ and the three shifts of
\cite{Shears}. Two estimates replace the iteration on groups
of directions. First we study three independent rows of
frequencies by taking differences at two scales. Next we
divide a cube of eight frequencies into two tetrahedra.
Either determines the other up to short arcs, and a single
face detects a rational frequency. Its denominator divides
the row, so we can divide the row by that denominator and
estimate together a whole family of frequencies. The
argument for three slopes does not require the higher dimensional graph estimate
of \cite[Appendix C]{Column}.

\subsect{Organization and sources}
Sections~\ref{sec:inverse}--\ref{sec:amplification} prove the
estimate on one column and its application to balanced products.
Sections~\ref{sec:lines}--\ref{sec:products} prove
Theorem~\ref{th:bil}. Sections~\ref{sec:model}--\ref{sec:primes}
combine the two estimates. To give a complete deduction we
include the parts of \cite{Column,Shears} that are still used,
in particular the three squares with Li's correction,
the model and the selection of factors. The appendices adapt
the conductor estimate and the calculation with three short
intervals from \cite[\S\S5,9]{Column}. All arguments drawn
from the recent preprints of Li, Pei and Thrubwell are
given here. For the deduction about primes the principal
external estimates are the convolution estimates of
Fouvry and Radziwi\l\l{} and Maynard, and the correlation of
rank-three Kloosterman sums recalled in
Appendix~\ref{sec:intervals}, in addition to the classical
results cited in the proof.

Write $\T=\R/\Z$, $\norm t_{\T}$ for distance to the nearest
integer, and $\tau$ for the divisor function. An overline
denotes complex conjugation or modular inversion according to
the argument. Use $\les$ for an upper bound up to $Y^{o(1)}$,
or the corresponding factor at the stated large scale.
All estimates with this notation are uniform in the allowed
weights and choices of intervals.

\section{Completing an integer column}\label{sec:inverse}

For a primitive integer column $v$, the solutions of
$\det(v,w)=D$ are the translates of any one solution by
integer multiples of $v$. We need the location of this
progression even if we keep only one residue class of $w$.
Write $|v|$ for the Euclidean length and $|v|_\infty$ for
the maximum norm.

\begin{prop}\label{prop:complement}
Fix $r\ge1$. Write $\rho=\rho_r$, $H=Y^{\rho/16}$ and take
a convex set $\cB\subset[-HY,HY]^2$ on which
$|v_i|\ge Y/H$ for one fixed coordinate $i$.
Let $1\le d\le Y^{1/12}$ be integral and let $k,D$ be integers
with $1\le|kD|\le Y^{2-5\rho/2}$. For each
$\alpha\bmod d$ with $(\alpha_1,\alpha_2,d)=1$ prescribe
$\beta(\alpha)\bmod d$ such that
$\det(\alpha,\beta(\alpha))\equiv D\bmod d$.
For each primitive $v\in\cB\cap\Z^2$ take $w$ satisfying
\[
           \det(v,w)=D,\qquad w\equiv\beta(v\bmod d)\pmod d .
\]
Let $A$ be $1$-bounded modulo $d$ on the plane and
$l_j,f_j$ as in Theorem~\ref{th:inverse}. Then
\begin{equation}\label{eq:complement}
  \abs{\sum_{\substack{v\in\cB\cap\Z^2\\ v\ {\rm primitive}}}
      A(v)\,e\left(\frac{k}{d}\,t(v,w)\right)
                   \prod_{j=1}^r f_j(l_j v)}
                      \ll_r Y^{2-\rho},
\end{equation}
where $t(v,w)$ can be either $w_i/v_i$ or
$(v\cdot w)/|v|^2$.
\end{prop}

The prescribed class is attainable. By B\'ezout, the primitive
column $v$ extends to a basis of determinant one. In that
basis the kernel of $\det(v,\cdot)$ modulo $d$ is freely
generated by $v$. Thus the allowed $w$ are unique modulo $dv$,
and the phase is independent of the choice.
Taking $d=1$, $D=-1$, $v=(q,n)^t$ and $i=1$ gives
Theorem~\ref{th:inverse}.

\subsect{A lattice for each line}
We use the lattices associated to lines modulo a prime,
as in Thrubwell \cite[Section~4.1]{Thrubwell} on determinant
equations. His page~3 also announces a Mellin inverse theorem
for weights on the four entries of a matrix of determinant
one. Here we retain the phase of the correction required
to complete the column over $\Z$.
Choose a prime $P\in[Y^{1/3},2Y^{1/3}]$ with $P\nmid kD$,
possible for large $Y$ by the prime number theorem.
Put $Z=Y^{9\rho/16}$.
Each line through the origin in $\F_P^2$ defines a lattice
of index $P$ by inverse image in $\Z^2$.

Omit lines on which some $l_j$ vanishes modulo $P$, and lines
whose lattice contains a nonzero vector shorter than
$\sqrt P/Z$. These are $O_r(P/Z^2)$ lines. Each $l_j$
is nonzero modulo $P$, and each short vector specifies
just one line. Each line contains the reductions of
$O(H^2Y^2/P)$ points of the box by counting modulo $P$.
Hence the omissions cost $O_r(H^2Y^2/Z^2)$.

Group the remaining lines by the length of a shortest nonzero
lattice vector, comparable to $\sqrt P/J$ with $J$ a power
of two, $1\le J\le Z$. As above each group has $O(P/J^2)$
lines. Work in a single group. For each of its lattices
choose one oriented basis matrix $B$ with
\[
         \det B=P,\qquad \norm B\ll J\sqrt P,\qquad
                       \norm{B^{-1}}\ll J/\sqrt P .
\]
Indeed a shortest nonzero vector has length $O(\sqrt P)$
by the pigeonhole principle. Extend it to a basis and
reduce the other vector along the first. Its perpendicular
component has length $O(J\sqrt P)$. The norms here
are operator norms.

Every primitive $v$ retained has a unique representation
$v=Bh$ with $h$ primitive, since $v$ is nonzero modulo $P$.
Conversely for primitive $h$ it suffices to check
$Bh\ne0\bmod P$, as $B$ is invertible at every other prime.
Choose a nonzero row $L_B$ of $B$ modulo $P$.
The reduction has rank one, so this test reads $L_B h\ne0$.
All the $h$ under consideration satisfy
\begin{equation}\label{eq:sizeh}
      Y/(C H J\sqrt P)\le |h|\le L,\qquad
                         L=C H JY/\sqrt P
\end{equation}
for a large absolute $C$.

There are $O(PJ^6)$ ordered pairs $B,B'$ with proportional
rows $L_B,L_{B'}$. In fact the columns of the adjugate of $B$
belong to the common kernel modulo $P$. Thus $B' B^{-1}$
is integral, with entries $O(J^2)$. For fixed $B$ this
leaves $O(J^8)$ choices of $B'$.

\subsect{The correction in two bases}
For each primitive $h$, independently of $B$, take $w_0$ with $\det(h,w_0)=D$.
Prescribe its residue modulo $d$ using only $h\bmod d$,
as above. Write
\[
              v=Bh,\qquad w=\frac{B w_0+z B h}{P}.
\]
The determinant is $D$ for any $z$. Integrality specifies
\[
                 z\equiv z_B=-\frac{L_Bw_0}{L_Bh}\pmod P .
\]
The other condition is $zBh\equiv P\beta(Bh)-B w_0\bmod d$.
Its right hand side is in the kernel of $\det(Bh,\cdot)$
modulo $d$, since both determinants are $PD\bmod d$.
Thus it gives a unique residue $z_{d,B}$ depending only on
$h\bmod d$ and $B$. Combine the two residues by the Chinese
remainder theorem.

For $h^\perp=(-h_2,h_1)^t$ write
$w_0=\lambda_h h+D h^\perp/|h|^2$. Both choices of $t$
satisfy
\begin{align}
 e\left(\frac{k}{d}t(v,w)\right)
  &=e\left(\frac{k\lambda_h}{Pd}\right)
    e_d(k\ov P z_{d,B})e_P(k\ov d z_B)
         +O\left(\frac{|kD|H^2 Z^2}{Y^2}\right).                       \label{eq:phase}
\end{align}
Indeed the error in $t$ is at most
$|D|\norm B H/(P |h|Y)$ by \eqref{eq:sizeh}.
For $d=1$ we omit the factor $e_d$.
Over all the groups the total error is
$O(|kD|H^4 Z^2)$, since each $v$ contributes at most once.

The real phase involving $\lambda_h$ is common to all bases.
The finite phases have the difference
\begin{equation}\label{eq:diffbases}
          z_B-z_{B'}=
       \frac{D\,\det\binom{L_B}{L_{B'}}}
                 {(L_Bh)(L_{B'}h)}\qquad\text{in }\F_P.
\end{equation}
For example, for rows $(1,0),(0,1)$ the difference is
$-w_{0,1}/h_1+w_{0,2}/h_2=D/(h_1h_2)$ when both entries of
$h$ are nonzero. Taking the determinant after applying the
two rows gives \eqref{eq:diffbases} in general. In particular
$w_0$ has disappeared.

Apply Cauchy's inequality in $h$ to the main term of
\eqref{eq:phase}, removing the common phase. The square is
bounded by $O(L^2)$ times a sum over $h$ of squared sums over
bases. Extend this nonnegative sum to every integer
$h\in[-L,L]^2$. To define the added terms use zero on
$h=0\bmod P$ and on rows with $(h_1,h_2,d)>1$.
Elsewhere choose $w_0$ separately modulo $P$ and modulo $d$
with determinant $D$, using the prescribed rule for the
latter. These choices suffice for all the finite phases,
and \eqref{eq:diffbases} still holds. In the expanded square the
pairs with common kernel cost $O(L^4P J^6)$ including the
Cauchy factor.

\subsect{Weights in two directions over the field}
For any other pair put $U=L_Bh$, $V=L_{B'}h$. Up to a
$1$-bounded factor modulo $d$, the weight on $h$ is the
product of the indicator of a convex subset of the box,
$2r$ functions on the rows $l_j B,l_j B'$ and
\[
        K(U,V)=\ind_{UV\ne0}\,e_P(c/(UV)),\qquad
        c=k\ov d D\det\binom{L_B}{L_{B'}}\ne0 .
\]
The definition at a pole is zero. For each of the $2r$
integer rows $a_j$ take $u_j=(-a_{j,2},a_{j,1})^t$.
Modulo $P$ every row from $B$ is a nonzero multiple of
$L_B$ by the choice of lines. Consequently the step $du_j$
fixes $U$ and moves $V$ by a nonzero amount. For a row
from $B'$ the roles are reversed.

Translate the sum by $\sum_{j=1}^{2r}d u_j t_j$ and
average over independent integers $0\le t_j<P$.
Leave the convex region in place. The displacement is
\[
       O_r(Y^{1/6} JP^{3/2})\ll_r L Y^{-1/6},
\]
using the upper bounds on $d$ and the original rows.
The resulting error is $O_r(L^2Y^{-1/6})$ by translating
along each coordinate in turn and counting in the
intervals on parallel lines. The factor modulo $d$ is
unchanged and the $j$th weight is independent of $t_j$.

For fixed $h$ apply Cauchy's inequality to the average in
the $t_j$, successively removing the factors missing one
variable. At stage $j$ apply it in the other variables,
including all earlier copies. The $2^{2r}$th power of the
modulus is bounded by the mean of the alternating product of
$K$ over the resulting cube. In each pair of samples the
first value and the difference are independent uniform
residues. Thus the base $(U,V)$ is now uniform, as both
axes occur. The increments are independent uniform steps,
$r$ along each axis.

Off the poles the product equals
\[
 e_P\big(c A(U,t) A(V,s)\big),\qquad
 A(U,t)=\sum_{\omega\in\{0,1\}^r}
             \frac{(-1)^{|\omega|}}{U+\omega\cdot t}.
\]
The proportion of $(U,t)$ with no pole and $A(U,t)=0$ is
$O_r(1/P)$. Indeed collisions among the shifts cost $O_r(1/P)$.
Otherwise the simple poles are distinct and the numerator
is a nonzero polynomial in $U$ of degree less than $2^r$.
The same applies on the other axis. On the set where both
values are defined and nonzero, dilate $(U,t)$ by a uniformly
chosen element of $\F_P^\times$. This preserves that set and
the mean becomes $-1/(P-1)$ by additive orthogonality.
Thus the cube mean is $O_r(1/P)$.

The contribution per pair before the Cauchy factor is
$O_r(L^2 P^{-1/4^r})$, absorbing the boundary cost.
There are $O(P^2/J^4)$ pairs in the group. Taking the square
root including the Cauchy factor gives
\[
 \ll_r L^2\left(J^3\sqrt P+\frac{P}{J^2}P^{-1/(2\cdot4^r)}\right).
\]
In the second term the factor $J^{-2}$ cancels the loss
$J^2$ in $L^2$. Sum over $J$, add the previous errors
and divide by $Y^2$. The bound becomes
\[
 \ll_r H^2/Z^2+\frac{|kD|H^4 Z^2}{Y^2}
       +H^2\big(Z^5 P^{-1/2}+(1+\log Y)P^{-1/(2\cdot4^r)}\big).
\]
The exponents of $Y$ here are at most $-\rho,-9\rho/8$,
$47\rho/16-1/6$ and $-25\rho/24+o(1)$, respectively. Since
$\rho\le1/28$, this proves Proposition~\ref{prop:complement}.

\section{Four forms on a column}\label{sec:column}

Identify a function supported on the integers in
$(-P_0/2,P_0/2)$ with a function on $\F_{P_0}$ via the
centred representatives, for odd $P_0$ prime. The height of
a rational number is the maximum of the positive denominator
and the absolute numerator in lowest terms.

\begin{lem}\label{lem:column}
Fix $0<c\le \rho_4/16$ and a positive integer $J$. Suppose
\[
  2\le H_1\le Y^{c/16},\qquad 1\le d,|D|\le H_1,\qquad
                   Y/H_1\le P_0\le H_1Y
\]
with $d,D$ integral and $P_0$ prime. Let $W(v,w)$ be a
$1$-bounded function modulo $d$ times the indicator of
an intersection of at most $J$ half-spaces, open or closed,
with integral normals of maximum norm at most $H_1$ and
arbitrary thresholds. Assume the support imposes
\[
                    Y/H_1\le |v|\le H_1Y,\qquad |w|\le H_1Y .
\]
Let $\lambda_1,\ldots,\lambda_4$ be pairwise nonproportional
rational linear forms on the plane, with coefficients of
height at most $H_1$. Let the $f_j$ be $1$-bounded functions
supported on the integers in $(-P_0/2,P_0/2)$, vanishing on
nonintegers. If $\norm{f_1}_{\Gowers^3(\F_{P_0})}\le Y^{-c}$,
then
\begin{equation}\label{eq:column}
 \abs{\sum_{\substack{v,w\in\Z^2\\ \det(v,w)=D}}
        W(v,w)\prod_{j=1}^4 f_j(\lambda_j(v))}
                                     \les Y^{2-c/16}.
\end{equation}
\end{lem}

\begin{proof}
Fix the content $h$ of $v$, which divides $D$. Substitute
$hv$ for the original column and use $D/h$ and $h\lambda_j$
in place of $D$ and $\lambda_j$. Keep the same notation for
the resulting data, with $v$ now primitive and the height and
size bounds valid with $H=H_1^2\le Y^{c/8}$. In particular,
the original upper bounds $H_1Y$ on the two lengths are
still valid, and $|v|\ge Y/H$. There are $Y^{o(1)}$ choices
of $h$. Set $E=Y^{2c}$, $T=\lceil E\rceil$.

\subsect{Locating the complement}
Restrict $v$ to $[-H_1Y,H_1Y]^2$ with $|v_i|\ge Y/(2H)$
for at least one $i$. Use a bounded number of disjoint
rectangles on each of which such an $i$ is fixed.
Put $s=(v\cdot w)/|v|^2$. On the original support $|s|\le H_1^3$.
Use all the half-open cells $[t,t+1/T)$ meeting
$[-H_1^3,H_1^3]$, with $t\in T^{-1}\Z$. For $s$ in such a cell
replace $w$ by $tv$ only in the real inequalities. Even on
the enlarged rectangles and cells,
\[
           |w|\ll H^3Y,\qquad
           |w-tv|\le |v|/T+|D|/|v|\ll HY/E .
\]
A change forces one of the nonconstant integral boundary
forms to be within $O(H^2Y/E)$ of its threshold.

For each integral value of such a form there are
$\ll H^4Y^{1+o(1)}$ matrices, by the boundary count of
\cite[\S3]{Column} with the enlarged box. Indeed, permute rows
and columns to write the matrix with rows $(x,y),(u,z)$ and
the form as $bx+b'y+d'u+e'z$ with $b\ne0$. Put
\[
 X'=b^2x+bb'y+bd'u+b'd'z,\qquad V=by+d'z,\qquad U=bu+b'z .
\]
Together with $z$ these determine the matrix. The expression
$X'+(be'-b'd')z$ is fixed, and $X'z-VU=\pm b^2D$.
For each $z$, a nonzero product $VU$ costs $Y^{o(1)}$
by the divisor bound. A zero product forces $z\mid b^2D$
and leaves $O(H^4Y)$ pairs $(V,U)$ per $z$. This proves
the count. As each pair of columns has only one cell,
the total replacement error is $\ll_J H^6Y^{2+o(1)}/E$.

\subsect{Nonzero modes}
Fix a rectangle, a cell and the two residues $\alpha,\beta$
modulo $d$, omitting incompatible pairs and requiring
$(\alpha_1,\alpha_2,d)=1$. The real conditions
now cut out a convex set in the first column. Each primitive
$v$ in this set of residue $\alpha$ has precisely one
complement in the cell with residue $\beta$ if
\[
       z_v=\frac{v\cdot w}{d|v|^2}\bmod 1
              \quad\text{belongs to}\quad I=[t/d,(t+1/T)/d)\bmod1 ,
\]
and none otherwise. Any allowed representative of $w$ may
be used to define $z_v$. For $A(v)=\prod_j f_j(\lambda_j(v))$
we have, summing over these $v$,
\begin{equation}\label{eq:arc}
 \sum_v A(v)\ind_I(z_v)=\frac{1}{dT}\sum_v A(v)
    +O\big(H^2Y^2/E^2+Y^{2-\rho_4}\log(2E)\big).
\end{equation}

To see this, convolve the interval enlarged by $E^{-2}$ at
both ends with the Fej\'er kernel of order $\lceil E^4\rceil$.
The kernel has mass $O(E^{-2})$ outside distance $E^{-2}$
from zero by integrating $O(E^{-4}/\norm t_\T^2)$ there.
Adding an upper bound for this mass gives a majorant.
Shrinking the interval and subtracting the bound gives a
minorant, with the conventions of an empty or full interval
when necessary. Both polynomials have constant coefficient
$|I|+O(E^{-2})$ and Fourier $\ell^1$ norm $O(\log(2E))$.
For complex weights use the majorant and bound the error
by the unweighted sum of the difference of the two polynomials.

Each nonzero mode satisfies Proposition~\ref{prop:complement}
with $r=4$. Clearing the two denominators of each row gives
integer coefficients at most $H^2$ in modulus. Divide inside
the corresponding function, retaining zero on nonintegers.
Also $2H\le Y^{\rho_4/16}$ and $\lceil E^4\rceil H\le
Y^{2-5\rho_4/2}$. The same result applies with all weights
equal to one. This proves \eqref{eq:arc}. There are
$O(H^6E)$ choices including the residues, so the total error
is $\les H^8 Y^2(E^{-1}+E Y^{-\rho_4})$.

\subsect{The constant mode}
For $A_0=Y^{c/2}$ we claim that
\begin{equation}\label{eq:mode}
       \abs{\sum_v A(v)}\les Y^2H_1^2(A_0Y^{-c}+1/A_0).
\end{equation}
Open primitivity by M\"obius inversion up to $\lfloor A_0\rfloor$.
The tail costs $O(\sum_{A_0<b\le H_1Y}(H_1Y/b)^2)$ since $v\ne0$.
For each small $b$, retain $v$ as the variable and impose
$v\equiv0\bmod b$. Test integrality of each argument by
a congruence and its support by two inequalities. We may
now read the arguments over $\F_{P_0}$ using inverses of
denominators. The four forms are pairwise independent there,
since the nonzero integer determinants of the cleared rows
have modulus at most $2H^4<P_0$.

Partition the box into $O((1+H_1Y/P_0)^2)$ rectangles of at most
$P_0$ consecutive integers in each coordinate. On each one
the restrictions admit an expansion in characters of the
plane over $\F_{P_0}$ at total cost $(\log Y)^{O_J(1)}$.
In detail, open each linear congruence at cost one.
Clear denominators in each linear inequality, including $T$
where necessary. Use the Fourier series of an interval with
integer period larger than twice the maximum absolute value
of the form on the box. A polynomial period suffices,
irrespective of the threshold, so this costs $O(\log Y)$ by
the geometric sum. Each resulting real linear phase on the
rectangle expands on the field at cost $O(\log^2 P_0)$,
using the geometric sum on each interval of representatives.

Absorb each character into two independent forms other than
the first. For the complete average in the plane, translate
along the kernel of the second form, average over the
translation and use Cauchy's inequality to remove that form.
Repeat in the kernels of the third and fourth. Each kernel
maps bijectively to the field under the first form, giving
three independent uniform increments. Thus the original
average has modulus at most $\norm{f_1}_{\Gowers^3}$.
The number of rectangles times $P_0^2$ is
$O(H_1^2Y^2)$. Summing over the small $b$ proves
\eqref{eq:mode}.

For each $\alpha$ with $(\alpha_1,\alpha_2,d)=1$ there are
$d$ compatible $\beta$, by the kernel calculation in
Section~\ref{sec:inverse}. There are $O(H_1^3 T)$ cells, so
the lengths $1/(dT)$ in \eqref{eq:arc} sum to $O(H_1^3d^2)$
over all choices. Including the contents, the left side
of \eqref{eq:column} divided by $Y^2$ is therefore
\[
  \les H^{12}(E^{-1}+E Y^{-\rho_4})
                  + H_1^7(A_0Y^{-c}+1/A_0)\ll Y^{-c/16}.
\]
Indeed $12c/8-2c=-c/2$ and $7c/16-c/2=-c/16$.
We keep the subpower loss at this stage.
\end{proof}

\section{Balanced products and the three squares}\label{sec:amplification}

We now show how the four forms arise. We adapt the amplification
of \cite[\S2]{Column}, including the correction of
\cite[Lemma~4.3]{LiFixed}. We give the counts since the much
larger admissible heights in Lemma~\ref{lem:column} allow
different choices at all three squares. Throughout the
application write
\begin{equation}\label{eq:rawcost}
 \eta=10^{-17},\qquad \nu=\tfrac52\eta,\qquad
 \sigma=2\eta,\qquad c=2.8\cdot10^{-12},\qquad\lambda=512\eta .
\end{equation}

\begin{prop}\label{prop:raw}
Fix an integer $a\ne0$ and suppose
\[
  Y^{1-\nu}\le M,N,Q\le Y^{1+\nu},\qquad
  10M<P_0<20000 M
\]
with $P_0$ prime. Let $F,\xi$ be $1$-bounded on
$m\sim M,n\sim N$, extended by zero. Then
\begin{equation}\label{eq:raw}
 \norm F_{\Gowers^3(\F_{P_0})}\le Y^{-c}
 \ \Longrightarrow\
 S:=\sum_{\substack{q\sim Q\\(q,a)=1}}
 \abs{\sum_{mn\equiv a\bmod q} F(m)\xi_n}
             \ll_a Y^{2-\sigma}.
\end{equation}
\end{prop}

\begin{proof}
Put
\[
 L=Y^\lambda,\qquad H=L^{1/16},\qquad E=L^{1/200}.
\]
In particular $|a|\le H$ for large $Y$ and $Y^\nu<E$.
The first square creates two nearby products with a
common factor $n$. In the second we retain one auxiliary
prime on both sides. This gives an integral minor and
leaves two arguments of $F$ on the same column. The third
square introduces another two arguments on this column.

\subsect{First square}
Realize the absolute values in $S$ by coefficients $\gamma_q$
of modulus at most one, zero for $(q,a)>1$. For each $n$
insert the average over primes $p\sim L$ coprime to $n$.
Their number is $L^{1+o(1)}$ uniformly in $n$. Group by
$qp\bmod n$. Since $(q,n)=1$ on the support, Cauchy's inequality
over $n$ and the residue gives
\begin{equation}\label{eq:first}
 S^2\les \frac{N^2}{L^2}
 \sum_{n\sim N}\sum_{h\bmod n}
 \abs{\sum_{\substack{q\sim Q,\ p\sim L\ \mathrm{prime}\\
                      qp\equiv h\bmod n,\ (qp,n)=1}}
         \gamma_q\!\!\!\sum_{mn\equiv a\bmod q}F(m)}^2.
\end{equation}
Call the moduli $q_1,q_2$, the primes $p,\ell$ and the
two arguments $m,m_2$. Each sum on $m$ or $m_2$ has
$O(E^2)$ terms. The equality $q_1p=q_2\ell$ costs
$\les NQL E^4$ inside the double sum in \eqref{eq:first},
by the divisor bound. Otherwise $n$ divides a nonzero
difference, so it has $\les1$ choices. The conditions
$p=\ell$ or $(q_1q_2,p\ell)>1$ now cost $\les Q^2 L E^4$
by counting multiples. Discard these cases. Write
\begin{equation}\label{eq:r}
 q_1=gs,\quad q_2=gt,\quad (s,t)=1,\qquad
 sp-t\ell=rn,\qquad 0<|r|\le 4LE^2/g .
\end{equation}
We used $(g,n)=1$. Also $(sp,t\ell)=1$, so $(rn,stp\ell)=1$.
Discarding $g>H$ costs $\les Q^2 L^2 E^4/H$ by summing
$(Q/g)^2$.

We may further impose
\begin{equation}\label{eq:regular}
                         |r|\ge L/H,\qquad (m,r)\le H .
\end{equation}
Indeed, for given $g,s,m$ there are $O(E^2)$ choices of
$n$ by the original congruence, since $(m,gs)=1$. Given also
$\ell,r$, the congruence $sp\equiv rn\bmod\ell$ leaves
$O(1)$ choices for $p$. Then $t$ is fixed, with $O(E^2)$
choices left for $m_2$. There are $\les LE^2/H$ rejected
nonzero $r$, by counting small integers and multiples of
divisors of $m$ larger than $H$. Summing $Q/g$ over $g\le H$
gives a cost $\les QML^2 E^6/H$. Let $\cW$ denote the sum
of the retained terms in the expansion, with their weights.
We have proved
\begin{equation}\label{eq:firstloss}
           S^2/Y^4\les E^{10}/H+
                     E^2|\cW|/(Y^2 L^2).
\end{equation}
\subsect{Second square with a common prime}
For given $s,t$ choose the unique integers $u,v$ with
$su-tv=a$ and $1\le u\le t$. In particular $|v|\ll Q/g$.
Reduction of the two congruences modulo $s,t$, respectively,
using \eqref{eq:r}, gives integers $j,k$ with
\begin{equation}\label{eq:j}
      \ell m=js+rv,\qquad p m_2=kt+ru,\qquad
                  |j|,|k|\ll Lg E^2 .
\end{equation}
For instance $\ell mn\equiv\ell a\bmod s$ and
$rvn\equiv-t\ell v\equiv\ell a\bmod s$. Conversely, for
integral arguments the full congruences are exactly
\begin{equation}\label{eq:lifts}
   g\ell\mid vp-u\ell+jn,\qquad gp\mid vp-u\ell+kn.
\end{equation}
Multiplying the two expressions on the right by $s,t$
gives $\ell(mn-a),p(m_2n-a)$, respectively. We do not
assume $(g,st)=1$.

Keep $\ell$ together with $g,s,t$ in Cauchy's inequality.
Write $z=(p,r,j,k)$, with weight
$B_z=F(m)\ov{F(m_2)}$ if all conditions hold, zero otherwise.
Here $n,m,m_2$ are given by \eqref{eq:r} and \eqref{eq:j}.
There are $O(Q^2L)$ outer choices. Hence
\begin{equation}\label{eq:second}
 |\cW|^2\ll Q^2 L\,\cV,\qquad
        \cV=\sum_{g,s,t,\ell}\abs{\sum_z B_z}^2 .
\end{equation}
Use primes on the symbols for the second copy
$z'=(p',r',j',k')$. Both copies have the same $\ell$.
For given $g,s,t,\ell,p$ the number of $n$ is bounded by the
divisor function of $|sp-t\ell|$. Thus there are
$\les Q^2 L^2 E^4$ outer choices together with one $z$ and
$\les Q^2 L^3 E^8\le Y^2 L^3 E^{10+o(1)}$ terms in the expansion.

\subsect{An integral minor}
Define
\begin{equation}\label{eq:minor}
 d=\frac{jr'-j'r}{\ell}=\frac{r'm-rm'}s,\qquad
              b=jt+ru,\qquad b'=j't+r'u .
\end{equation}
The fractions agree by \eqref{eq:j}, so $(s,\ell)=1$
makes $d$ an integer, with $|d|\ll L E^4$. We retain
\begin{equation}\label{eq:transverse}
                |d|>L/H^4,\qquad rk'-r'k\ne0 .
\end{equation}
To see the cost, fix the outer variables and $z$.
For each $d$, the equality $r'm-rm'=sd$ determines $r'$
modulo $|r|/(m,r)\ge L/H^2$. There are $O(H^2 E^2)$
possibilities and each fixes $m'$. There are $O(E^2)$
choices of $n'$ by $m'n'\equiv a\bmod gs$ and $(gs,a)=1$.
Now $p'$ is fixed and there are $O(E^2)$ choices for
$m'_2$. Thus the small $d$, including zero, give
$O(LE^6/H^2)$ choices. If $rk'=r'k$ then
$r p'm'_2=r'p m_2$. Since $(p',r')=1$, the prime $p'$
divides $p m_2$, leaving $\les E^4$ choices by the
divisor estimate above. Writing $\cV_*$ for the retained
sum we obtain
\begin{equation}\label{eq:secondloss}
             |\cV-\cV_*|\les Y^2 L^3 E^{12}/H^2 .
\end{equation}

Set $X=(m,m')^t$, $B=(b,b')^t$. The matrix identity
\[
  \begin{pmatrix}\ell m& b\\ \ell m'& b'\end{pmatrix}
  =\begin{pmatrix}j&r\\j'&r'\end{pmatrix}
    \begin{pmatrix}s&t\\v&u\end{pmatrix}
\]
gives
\begin{align}
  &\det(X,B)=ad,\qquad sb=t\ell m+ar,\qquad
                   sb'=t\ell m'+ar',\label{eq:det}\\
  &s=\frac{r'm-rm'}{d},\quad v=\frac{-j'm+jm'}{d},\quad
  t=\frac{r'b-rb'}{\ell d},\quad
  u=\frac{-j'b+jb'}{\ell d}.\label{eq:recover}
\end{align}
In particular $b,b'\asymp LM$, since $s,t\asymp Q/g$
and $|ar|+|ar'|\ll HLE^2/g=o(t\ell M)$.

\subsect{Third square}
There are $O(Y^2L^2 E^8 H)$ possible matrices $(X,B)$.
Indeed for fixed $X$, put $h=(m,m')$. There are
$O(LE^4 |a|/h)$ nonzero $d$ with $h\mid ad$ in the required
range. Given such a $d$, possible $B$ lie on a progression
of step $X/h$, with $O(Lh)$ points in the box. Sum over $X$
and use $|a|\le H$.

For a fixed matrix, $d$ is determined. A choice
$\pi=(g,\ell,z,z')$ is admissible if \eqref{eq:recover}
and the earlier formulas recover a term of $\cV_*$
satisfying all the conditions. This term is unique. The
two remaining arguments are
\begin{align}
 L_{\pi,1}(B)=m_2&=\frac{b+(k-j)t}{p}
       =\frac{(kr'-rj')b+r(j-k)b'}{p\ell d},\label{eq:lines}\\
 L_{\pi,2}(B)=m'_2&=\frac{b'+(k'-j')t}{p'}
       =\frac{(k'-j')r'b+(jr'-k'r)b'}{p'\ell d}.\notag
\end{align}
The determinant of the two numerator rows is
$\ell d(kr'-rk')\ne0$. Removing $F(m)\ov{F(m')}$ by
Cauchy's inequality gives
\begin{align}
 |\cV_*|^2&\ll Y^2L^2 E^8 H\cU,\label{eq:third}\\
 \cU&=\sum_{X,B}\abs{\sum_{\pi\ \mathrm{admissible}}
       \ov{F(L_{\pi,1}(B))}F(L_{\pi,2}(B))}^2 .\notag
\end{align}
\subsect{How often can a direction recur?}
Fix the matrix $(X,B)$. A prescribed direction for either
form in \eqref{eq:lines} leaves
\begin{equation}\label{eq:multiplicity}
                        \les H^9 E^2
\end{equation}
admissible choices. For the first form, take a primitive
representative $(A,C)$, necessarily of height polynomial in $L$
if a choice exists. We have
\[
  (kr'-rj',r(j-k))=h_0(A,C),\qquad p\ell d m_2=h_0(Ab+Cb')
\]
with $h_0$ a nonzero integer. If $p\nmid h_0$ then $p$
divides the fixed nonzero integer $Ab+Cb'$. If $p\mid h_0$
then $p\mid j-k$ since $(p,r)=1$, so $p\mid b$ by
\eqref{eq:lines}. Thus there are $\les1$ choices for $p$.
Next,
\[
                 s(pm-b)=r(mn-a),\qquad (s,r)=1 .
\]
Hence $r$ divides $pm-b\ne0$, again leaving $\les1$ choices.

Li \cite[Lemma~4.3]{LiFixed} pointed out that fixing
the first direction still leaves a choice for $k'$.
He counts it by the second congruence in \eqref{eq:lifts}
for the primed copy. We count both $k$ and $k'$,
retaining the dependence on $g$ in \eqref{eq:r}.

Fix $g\le H$. Both $r'm\equiv rm'$ and $r'b\equiv rb'$
hold modulo $|d|$. They put $r'$ in at most one class
modulo $|d|/(m,b,d)$. By \eqref{eq:det} and \eqref{eq:regular},
$(m,b)\le |a|(m,r)\le H^2$. Since $|d|>L/H^4$
and $|r'|\le4LE^2/g$, there are
\[
                 O(1+H^6E^2/g)=O(H^6E^2/g)
\]
choices for $r'$. The prime $\ell$ divides
$r'b-rb'=\ell d t\ne0$, leaving $\les1$ choices.
Also $r'\mid p'm'-b'$ leaves $O(H^2)$ choices for $p'$,
since $|r'|/(m',r')\ge L/H^2$.

Now \eqref{eq:recover} gives $s,t$ without using $j,j'$.
These moduli determine $u,v$, and we recover $n,n',j,j'$
from \eqref{eq:r} and \eqref{eq:j}. The congruences
\[
             m_2n\equiv m'_2n'\equiv a\bmod gt
\]
give at most $(1+M/(gt))^2\ll E^4$ pairs $(m_2,m'_2)$,
since $(nn',gt)=1$ and $gt\sim Q$. Each pair determines
$k,k'$ by \eqref{eq:j}. Summing over $g$ gives
\[
     \#\{\pi:\text{first direction prescribed}\}
             \les H^8E^6\sum_{g\le H}1/g\ll H^9E^2 ,
\]
using $E^4\log(2H)\ll H$.
This proves \eqref{eq:multiplicity}. Interchanging the
copies changes the sign of $d$ and proves the other case.

In the expansion of $\cU$ there are $\les Y^2L^3 E^{10}$
matrices counted with one admissible choice, by the count
after \eqref{eq:second}. For each of the four possible
cross-pairings, use \eqref{eq:multiplicity} on the second
choice. The total cost of proportional directions is
\begin{equation}\label{eq:thirdloss}
                       \les Y^2 L^3 E^{12} H^9.
\end{equation}

\subsect{Reading the conditions in the new coordinates}
For the rest of $\cU$ fix $d$ and both choices
$\pi,\wt\pi$. This costs at most $L^{32}$. Indeed there are
$21$ integers including $d$, each of modulus $<L^{11/10}$ by
\eqref{eq:r}, \eqref{eq:j} and the bound on $d$. We will sum over $B,X$ with
$\det(B,X)=-ad$. It is important here that no conditions
with large moduli survive on the columns.

First, the formulas \eqref{eq:recover} give $su-tv=a$
by the determinant, separately for both choices.
Requiring $(gst,a)=1$ now ensures $(s,t)=1$. All the
other conditions on $g,s,t$ are size restrictions or
coprimalities with fixed small integers, including $p,p',\ell$.
Integrality of $s,t,u,v$ and of the values in \eqref{eq:r},
\eqref{eq:j} and \eqref{eq:lines} can be tested by
congruences. These formulas are linear once the choices
are fixed, with $n=(sp-t\ell)/r$ and the corresponding
expression for $n'$ used before testing the lifts. The same holds for \eqref{eq:lifts}, which
gives both original congruences, including their common
part. In particular $(n,gst)=1$ is automatic, as is
$(n',gst)=1$. Also $(n,p\ell)=1$ follows from
$rn=sp-t\ell$ and $(sp,t\ell)=1$, and likewise for $n'$.
We allow $p=p'$. The conditions in \eqref{eq:regular}
use only small moduli. Conversely these tests, the size
conditions including $1\le u\le t$, and the conditions
on the choices themselves recover the terms of
\eqref{eq:third} exactly.

Here are explicit bounds on the heights and modulus.
For either choice, put
\[
  D_0=|d\ell r r' p p'|,\qquad
  D_1=D_0|g a p p'\ell r r'|.
\]
All linear expressions for the recovered integers have
denominators dividing $D_0$. Indeed \eqref{eq:recover} uses
$\ell d$, the two values of $n$ require also $r,r'$, and
the two values in \eqref{eq:lines} require $p,p'$.
The divisibilities in \eqref{eq:lifts} and all remaining
coprimalities or gcd tests on recovered integers use moduli
dividing $|g a p p'\ell r r'|$. In particular coprimality
of $q_1q_2$ to $p\ell$ and $p'\ell$ needs only these primes.
Consequently $D_1$ suffices for the periodic conditions.
It is at most $|a|L^{12\cdot11/10}\le L^{14}$.
The coefficients after multiplying
the real inequalities by $D_0$ have modulus at most $L^{32}$,
since before multiplication the numerators in
\eqref{eq:recover}, \eqref{eq:r} after substitution and
\eqref{eq:lines} have degree at most four in the small
integers with a bounded number of terms.

Take the product of the two periods. Lemma~\ref{lem:column}
applies with $v=B,w=X$, $D=-ad$, $H_1=L^{32}$ and an absolute
bound on the number of half-spaces. In fact $b,b'\asymp LM$,
$m,m'\asymp M$ and the four forms on $B$ have distinct
directions. Conjugation preserves the Gowers norm. Since
$32\lambda<c/16$, the height is admissible and this part
of $\cU$ is $\les L^{32}Y^{2-c/16}\ll_a Y^2$.

Together with \eqref{eq:thirdloss}, \eqref{eq:third},
\eqref{eq:secondloss} and \eqref{eq:second} this gives
\begin{align*}
 \cU&\les Y^2 L^3 E^{12}H^9,\\
 \cV&\les Y^2 L^3(E^{12}/H^2+L^{-1/2}E^{10}H^5),\\
 |\cW|/(Y^2 L^2)&\les E(E^6/H+L^{-1/4} E^5 H^{5/2}).
\end{align*}
The right side of \eqref{eq:firstloss} is therefore
$\les E^{10}/H+E^9/H+L^{-1/4}E^8H^{5/2}$.
Each term saves more than $2\sigma$ in the exponent
of $Y$, since
\[
 \lambda\min\left(\frac1{16}-\frac{10}{200},
               \frac1{16}-\frac9{200},
               \frac14-\frac8{200}-\frac5{32}\right)> 2\sigma .
\]
This proves \eqref{eq:raw}.
\end{proof}

\section{A rational approximation test on three rows}\label{sec:lines}

Theorem~\ref{th:bil} will require controlling many frequencies
$t$ in a single row $m$, each with $\norm{mt-b}_\T$ small.
One way a frequency can be important is that three independently
chosen rows admit a fourth which completes a parallelogram.
For example if the rows are $a,x,y,x+y-a$, with frequencies
$\alpha,\xi,\zeta,\xi+\zeta-\alpha$, the four window conditions
give
\[
           (x-a)(\zeta-\alpha)+(y-a)(\xi-\alpha)
                         \simeq 0\pmod1 .
\]
This section extracts a rational frequency from that relation.
We work with $I=(M,2M]\cap\Z$ and use $\norm{\cdot}_\T$
also on real numbers. All constants in estimates with
$\ll,\gg$ in the hypotheses may be fixed in advance.

\subsect{Two elementary recurrence estimates}
If $\norm{un+v}_\T\le w$ on at least $\delta M$ integers
in an interval of length at most $4M$, where
$0<\delta\le1$, $w=o(\delta)$ and $\delta^2 M\to\infty$,
there is an integer
\begin{equation}\label{eq:linear}
           1\le q\ll\delta^{-1},\qquad
                  \norm{qu}_\T\ll\delta^{-2}w/M .
\end{equation}
Indeed, two consecutive hits give a gap $q\ll1/\delta$
with $r=\norm{qu}_\T\le2w$. If $r=0$ we are done.
Otherwise each progression of step $q$ has
$O((1+Mr/q)(1+w/r))$ hits by lifting to the real line.
The sum over the progressions is $O(qw/r+Mw)$, as required.

If $\norm{\lambda n^2+\mu n+\nu}_\T\le w$ on at least
$\delta M$ integers of $I$, with $w=o(\delta^{13})$ and
$M\delta^{12}\to\infty$, there is an integer
\begin{equation}\label{eq:quadratic}
  1\le Q\ll\delta^{-7},\quad
  \norm{Q\lambda}_\T\ll\delta^{-13}w/M^2,\quad
  \norm{Q\mu}_\T\ll\delta^{-14}w/M .
\end{equation}
Indeed, $\gg\delta^2 M$ differences $h$ give simultaneous
hits at $n,n+h$ for $\gg\delta^2 M$ values of $n$, by
counting pairs. Apply \eqref{eq:linear} to the difference
of the polynomials. This gives $r_h\ll\delta^{-2}$ with
$\norm{2r_h h\lambda}_\T\ll\delta^{-4}w/M$.
The same $r$ works for $\gg\delta^4 M$ values of $h$.
Apply \eqref{eq:linear} in $h$, including $2r$ in the
resulting denominator, to get $q_0\ll\delta^{-6}$ with
$\norm{q_0\lambda}_\T\ll\delta^{-12}w/M^2$.
On the original set $\norm{q_0\mu n+q_0\nu}_\T\ll
\delta^{-12}w=o(\delta)$. One last use of \eqref{eq:linear}
proves \eqref{eq:quadratic}.

\subsect{Two scales of differences}
\begin{lem}\label{lem:incidence}
Let $Z\to\infty$, $M\ge Z^{100}$, $a\in I$ and
$\alpha,b\in\T$. Let $f,g$ be defined on subsets of $I$
with values in $\T$, with $\norm{yf(y)-b}_\T\ll Z/M$
throughout the domain of $f$. Suppose $\gg M^2/Z$ pairs
in the respective domains satisfy
\begin{equation}\label{eq:cross}
     \norm{(x-a)(f(y)-\alpha)+(y-a)(g(x)-\alpha)}_\T\ll Z/M .
\end{equation}
Then for some common integer $1\le q\le Z^{37}$ we have
$\norm{q f(y)}_\T\le Z^{87}/M^2$ on $\gg M/Z^5$ rows $y$.
\end{lem}

\begin{proof}
Retain $\gg M/Z$ rows $y$ with $\gg M/Z$ neighbours $x$
each, by removing low degrees. In any family of the retained
rows and for any $C Z\le L\le M$, there are two columns
$x_1,x_0$ with
\[
          L/Z^2\ll|x_1-x_0|\le L
\]
having a proportion $\gg Z^{-2}$ of common neighbours in
that family. To see this, partition $I$ into $O(M/L)$
intervals of length at most $L$. For a row of degree $d$
there are $\gg d^2 L/M$ ordered pairs of neighbours in
the same interval, by Cauchy's inequality. Those within
distance $c_0 L/Z^2$ cost $O(d(1+c_0L/Z^2))$.
For $C$ large and $c_0$ small a fixed proportion remain.
There are $O(ML)$ possible pairs, proving the assertion.

First take $L=C Z$. Put $r=x_1-x_0$ and $u=g(x_1)-g(x_0)$.
Subtract the two instances of \eqref{eq:cross}. For
$\gg M/Z^3$ rows $y$ we have real errors
\begin{equation}\label{eq:lifterror}
     e_y\equiv r(f(y)-\alpha)+(y-a)u\pmod1,\qquad
                               |e_y|\ll Z/M .
\end{equation}
The small size of $r$ will allow us to multiply a second
relation by $r$. We want the coefficient of $e_y$ in that
relation to be large enough to gain another factor of $M$
on division.

Use the same selection on these common rows with their
original neighbours, this time with $L=M/Z^{12}$.
Obtain a difference $s$ with
$M/Z^{14}\ll|s|\le M/Z^{12}$ and $\gg M/Z^5$ common rows
still satisfying \eqref{eq:lifterror}. Let $u'$ be the
corresponding difference of $g$. Subtract as before, multiply
by $r$ and substitute \eqref{eq:lifterror} to give
\begin{equation}\label{eq:secondrows}
       \norm{s e_y+(y-a)v}_\T\ll Z^2/M,\qquad v=r u'-s u .
\end{equation}
Hence $\norm{(y-a)v}_\T\ll Z^{-11}$. By \eqref{eq:linear}
there is $q_1\ll Z^5$ such that the centred representative
$\beta$ of $q_1v$ satisfies $|\beta|\ll Z^{-1}/M$.
Both $q_1 s e_y$ and $(y-a)\beta$ are now $o(1)$ as real
numbers. Thus \eqref{eq:secondrows} gives
\[
             |q_1s e_y+(y-a)\beta|\ll q_1 Z^2/M .
\]
Divide by $q_1s$ and substitute in \eqref{eq:lifterror}.
For some $\lambda,\mu\in\R$ we have on these rows
\[
                  \norm{r f(y)-\lambda y-\mu}_\T\ll Z^{16}/M^2 .
\]
The window on $f$ gives
$\norm{\lambda y^2+\mu y-r b}_\T\ll Z^{16}/M$.
Apply \eqref{eq:quadratic} with $\delta\gg Z^{-5}$.
The hypotheses hold since $M\ge Z^{100}$. We obtain
$Q\ll Z^{35}$,
$\norm{Q\lambda}_\T\ll Z^{81}/M^3$ and
$\norm{Q\mu}_\T\ll Z^{86}/M^2$. Therefore
$\norm{Qr f(y)}_\T\ll Z^{86}/M^2$ with
$|Qr|\ll Z^{36}$. This gives the stated margins.
\end{proof}

\subsect{Independent frequencies and approximate parallelograms}
We will use two consequences. In the first the individual
frequencies have weights. In the second the centre can be
nonzero even when the window is much shorter than $1/M$.

\begin{cor}\label{cor:triple}
Suppose $Z\to\infty$ and $M\ge Z^{100}$. On each row
$m\in I$ give a discrete measure of mass at most one to
frequencies $t\in\T$ with $\norm{mt-b}_\T\le Z/M$.
Take three rows $a,x,y$ and frequencies $\alpha,\xi,\zeta$
independently, allowing a different system of measures
for each role. The total mass of triples with
\begin{align}
  \norm{(x+y-a)(\xi+\zeta-\alpha)-b}_\T&\le Z/M, \notag\\
  \norm{q\zeta}_\T&>Z^{87}/M^2\quad(1\le q\le Z^{37})                 \label{eq:norational}
\end{align}
is $O(M^3/Z)$, using counting measure on the rows.
\end{cor}

\begin{proof}
Fix $a,\alpha$. Subtract the three window relations from
the first test. The result is \eqref{eq:cross} with
$f(y)=\zeta$, $g(x)=\xi$ and constant four.
Independently in each role, sample one frequency per row,
leaving it undefined with the missing probability. In the
last role omit frequencies failing \eqref{eq:norational}.
For each realization Lemma~\ref{lem:incidence} bounds the
number of pairs by $O(M^2/Z)$. Take expectations and sum
over $a$.
\end{proof}

\begin{cor}\label{cor:para}
Let $N\ge M\ge Z^{170}$ and $Z\to\infty$.
Suppose $f$ on a subset of $I$ satisfies
$\norm{mf(m)-b}_\T\le Z/N$. If $\gg M^3/Z$ triples $a,x,y$
have $a,x,y,d=x+y-a$ in the domain and
\begin{equation}\label{eq:para}
       \norm{f(a)+f(d)-f(x)-f(y)}_\T\le Z/(MN),
\end{equation}
then on some row $m$ we have, for an integer $Q$,
\[
                 1\le Q\le Z^{37},\qquad
                 \norm{Q f(m)}_\T\le Z^{43}/(MN).
\]
\end{cor}

\begin{proof}
Call $m$ good if $\norm{q f(m)}_\T\le Z^{87}/M^2$ for
some $1\le q\le Z^{37}$. For any given vertex the number of
triples in \eqref{eq:para} with that vertex bad is
$o(M^3/Z)$. Otherwise, pass to a subsequence and by symmetry
place this vertex at $y$. Fix $a$ retaining $\gg M^2/Z$
pairs. The error in \eqref{eq:para} multiplied by $d$ is at most
$2Z/N$. Thus the window at $d$ and \eqref{eq:para} give
\eqref{eq:cross} with $\alpha=f(a)$, using $f$ on the bad
rows in the role of $y$ and the original $f$ for $x$.
Lemma~\ref{lem:incidence} contradicts the restriction on $y$.

Choose a parallelogram of good rows with
$|x-a|,|y-a|\ge M/Z^2$, since small gaps cost $O(M^3/Z^2)$
triples. Write $f(m)=r_m+s_m$ on each vertex, with $r_m$
rational of denominator $\le Z^{37}$ and $|s_m|\le Z^{87}/M^2$.
All four $m r_m$ are at distance $O(Z^{87}/M)=o(Z^{-74})$
from $b$ on $\T$. By separation of rationals they coincide,
say at $b'$. Also $r_a+r_d-r_x-r_y\bmod1$ has denominator
at most $Z^{148}$ and norm $O(Z^{87}/M^2)=o(Z^{-148})$,
so is zero. Thus with $b_0$ the centred lift of $b-b'$ we
have over the reals
\[
  m s_m=b_0+O(Z/N),\qquad |s_a+s_d-s_x-s_y|\le Z/(MN).
\]
Now
\[
  \frac1a+\frac1d-\frac1x-\frac1y
                =\frac{(x-a)(y-a)(x+y)}{adxy}
\]
has modulus $\gg 1/(MZ^4)$. Its product with $b_0$ is
$O(Z/(MN))$. Thus $|b_0|\ll Z^5/N$, giving
$|s_m|\ll Z^5/(MN)$ and the result with the denominator
of a single $r_m$.
\end{proof}

\section{Separating two directions with a common shift}\label{sec:separation}

A change of variable can move two slopes by the same amount.
In Section~\ref{sec:tetrahedra} we will need independent
movements. Here we give the case of the three-shift inequality
of \cite{Shears} that achieves this. The underlying separation
of directions is due to Kravitz, Kuca and Leng
\cite[Lemma~6.1]{KKL}, following Kuca \cite[Lemma~2.2]{Kuca}.
See also \cite[Appendix A]{Pei} and, for the general
concatenation problem, \cite{TaoZiegler}.

For a nonempty finite multiset $A$ in a finite abelian
group $K$, let $\mu_A$ be the law of the difference of two
independent uniform samples. Sums and differences of multisets
count multiplicities. For a list of entries $A_1,\ldots,A_k$
take independent $u_i\sim\mu_{A_i}$ and write
\[
  D_u V(z)=\prod_{\omega\in\{0,1\}^k}
           \cc^{|\omega|} V(z+\omega\cdot u),\qquad
  \B(A_1,\ldots,A_k;V)=\E_{z\in K,u}D_uV(z).
\]
Here and below $\B$ denotes a box average. Each such average
with $k\ge1$ is nonnegative, since for $u'$ from the first
$k-1$ entries we have
\begin{equation}\label{eq:square}
  \B(A_1,\ldots,A_k;V)=
     \E_{z,u'}\abs{\E_{a\in A_k}D_{u'}V(z+a)}^2 .
\end{equation}

For entries $K_n,A_n$ indexed by a uniform $n$ on a finite
set, and $|V|\le1$, we use
\begin{equation}\label{eq:split}
  \big(\E_n\B(K_n,A_n;V)\big)^8
     \le\E_{n_0,n_1}
          \B(K_{n_0},K_{n_1},A_{n_0}-A_{n_1};V)
\end{equation}
with independent indices on the right. To verify it, let
$u,h$ be the steps from $K_n,A_n$. Translate the base by
$-h$ and use symmetry in $h$. The average before taking
the eighth power is
\[
   \E_z\ov{V(z)}\,\E_{n,u,h}
                 V(z+h)\ov{V(z+h+u)}V(z+u).
\]
Cauchy's inequality in $z$ removes the outside factor.
Open the square and fix $n_0,n_1,h_0,h_1$. With
$F(z)=V(z+h_0)\ov{V(z+h_1)}$ the remaining average has
the form
\[
                 \E_{z,u_0,u_1} F(z)G_0(z+u_0)G_1(z+u_1)
\]
for $1$-bounded $G_i$. Its fourth power in modulus is at most
$\B(K_{n_0},K_{n_1};F)$. Indeed insert $u_i=a_i'-a_i$
and translate $z$ by $a_0+a_1$. Each $G_i$ now misses $a_i$.
Moving the average over $a_i$ inside a square and using
Cauchy's inequality removes $G_i$, first for $i=0$ then for
$i=1$. The product left after translating back is the
claimed box. By Jensen's inequality we can average this
bound in the fixed data. The difference $h_1-h_0$ has law
$\mu_{A_{n_0}-A_{n_1}}$, giving \eqref{eq:split}.
Extra entries independent of $n$ can be left in place
by conditioning on their increments, applying
\eqref{eq:split} to the product along them, and using Jensen.

\subsect{Three independent shifts}
Take $M,N,p$ as in Theorem~\ref{th:bil}. Set
\[
 H=\Z/\lceil10M\rceil\Z,\qquad K=H\times\F_p,\qquad
 T=\lfloor M/400\rfloor .
\]
Use representatives of $H$ starting at zero. Let $R\to\infty$
with $R=o(T)$ and $MR=o(p)$. For $\theta,\theta'\in\F_p$
and $1\le n\le R$ integral take
\[
     A_n=\{(t,-(\theta+n)t):1\le t\le T\},\qquad
     K_n=\{(t,-(\theta'+n)t):1\le t\le T\}.
\]
Write $\Delta_y V(m,x)=V(m,x+y)\ov{V(m,x)}$.
Use uniform shifts $1\le n_i\le R$ and put
\[
 \B_2(V)=\E_n\B(K_n,A_n;V),\qquad
 \B_3(U)=\E_{n_0,n_1,n_2}\B(K_{n_0},K_{n_1},K_{n_2};U).
\]

\begin{lem}\label{lem:shifts}
For $1$-bounded $V$ we have
\[
 \B_2(V)^{64}\ll R^{-2}+
   \left(\E_{|y|\le8MR}\B_3(\Delta_y V)\right)^{1/2}.
\]
\end{lem}
\begin{proof}
Apply \eqref{eq:split} with new indices $n,n_2$.
Keep $K_{n_2}$ fixed and apply it again to $K_n,A_n-A_{n_2}$
in the index $n$, obtaining $n_0,n_1$. By Jensen the left
side is bounded by the average of the boxes with the three
$K_{n_i}$ and the last entry
\[
                   A=(A_{n_0}-A_{n_2})-(A_{n_1}-A_{n_2}).
\]
In fact the first separation gives the power eight and
entries $K_n,K_{n_2},A_n-A_{n_2}$. The second raises this
to the eighth power again, with $K_{n_2}$ as the extra entry.
The two appearances of $A_{n_2}$ use independent samples.

For fixed shifts write a sample from $A$ as
$(v,-\theta v+\beta)$ with masses $\pi(v,\beta)$ and
$\pi_1(v)=\sum_\beta\pi(v,\beta)$. Apply \eqref{eq:square},
bringing the average over $v$ outside the square by Jensen's
inequality. Opening the conditional square introduces a
horizontal difference $y$ with probability
\[
   \lambda(y)=\sum_{v:\pi_1(v)>0}
       \frac{\sum_\beta\pi(v,\beta)\pi(v,\beta+y)}{\pi_1(v)}
                 \le\sum_v\max_\beta\pi(v,\beta).
\]
The new average is
$\sum_y\lambda(y)\B(K_{n_0},K_{n_1},K_{n_2};\Delta_y V)$.
This follows by translating the base, using symmetry of
$\lambda$ and commuting differences. Each box here is
nonnegative.

Put $a=n_0-n_2$, $b=n_1-n_2$, $D_0=\max(|a|,|b|)$.
For $D_0>0$ put $g=(a,b)>0$. The four samples $t_i,t_2'$
from $[1,T]$ satisfy
\[
 v=t_0-t_2-t_1+t_2',\qquad
                 \beta+n_2v=-a t_0+b t_1 .
\]
The first coordinate lifts uniquely, and after removing
$\theta$ the second relation has size $O(MR)=o(p)$.
For fixed $v,\beta$ the second equation leaves
$O(1+Tg/D_0)$ pairs $t_0,t_1$, as the step of a fibre has
maximum norm $D_0/g$. The first equation then costs at most
$T$ choices. This includes the case of one zero coefficient.
After division by $T^4$ and summation over $v$,
\[
                 \lambda(y)\ll g/(MD_0),\qquad |y|\le8MR
\]
on the support, with $y$ lifted to the integers.

If $D_0=0$ the cost is $R^{-2}$. For $L\ge1$,
$\mathbb P(D_0>0,\ Rg/D_0>L)\ll1/L$.
Indeed, condition on $n_2$ and count primitive pairs of
height $j=D_0/g<R/L$. There are $O(j)$ of them, each with
at most $R/j$ multiples. For the other triples we may bound
$\lambda(y)$ by $O(L/(MR))$ and then include all triples
by positivity. Thus the bound is
$O(R^{-2}+L^{-1}+L\,\E_{|y|\le8MR}\B_3(\Delta_y V))$.
Choose $L$ to be the inverse square root of the average,
or let $L$ tend to infinity if it vanishes.
\end{proof}

\section{Two tetrahedra of frequencies}\label{sec:tetrahedra}

In $\B_3$ each of the three shifts is independent.
We first exploit this independence to restrict three face
sums of frequencies to short arcs. Together with one exact
relation, these constraints let us pass to the squared Fourier
coefficients on just four vertices. Testing a face through
three of those vertices will then suffice.

Use $X,M,N,p,\eps$ of Theorem~\ref{th:bil} and $K,H,T$
of Section~\ref{sec:separation}, with
\[
 S=X^\eps,\qquad R=\lfloor M/S^3\rfloor,\qquad D=S^{520}.
\]
Thus $R=o(T)$, $MR=o(p)$, and $M\ge S^{16\cdot10^6}$
since $\gamma\ge8c$. Let $U$ be $1$-bounded on $K$, zero
off $m\in I=(M,2M]\cap\Z$. Use
\[
       \wh U_m(\xi)=\E_{x\in\F_p} U(m,x)e_p(-\xi x).
\]
Assume that
\begin{equation}\label{eq:support}
   \wh U_m(\xi)\ne0\quad\Longrightarrow\quad
                      \norm{m\xi/p}_\T\le4S/N .
\end{equation}
Define
\[
 \cR=\left\{\xi\in\F_p:
      \norm{q\xi/p}_\T\le\frac{4qS}{MN}
      \text{ for some integer }1\le q\le D^{1185}\right\},
\]
\[
 \mathcal E(U)=\E_{m\in I}\sum_{\xi\in\cR}|\wh U_m(\xi)|^2 .
\]

\begin{prop}\label{prop:tetra}
Uniformly in the slope of $\B_3$, we have
\begin{equation}\label{eq:tetra}
 \B_3(U)\ll D^{-1}
            +D^{14}S^4\big(D^{-32}+\mathcal E(U)\big)^{1/2}.
\end{equation}
\end{prop}

\begin{proof}
\subsect{Cutting the frequencies of a step}
Use indices $i=1,2,3$ for the three coordinates of the
cube. Write $\mu_i$ for the law of the step from $K_n$
averaged over its own shift $n$. We can allow a separate
slope $\theta_i$ at each entry. With the Fourier transform
of a measure taken without normalization, its multiplier at
a character of frequencies $(\tau,\xi)$, $\tau\in\T$ with
$|H|\tau=0$, is
\[
 \wh\mu_i(\tau,\xi)=\E_{1\le n\le R}
   \abs{\E_{1\le t\le T} e\big(t(\tau-(\theta_i+n)\xi/p)\big)}^2 .
\]
This belongs to $[0,1]$. Take $D_1=D,D_2=D^2,D_3=D^4$.
If the multiplier exceeds $1/D_i$, then for $\gg R/D_i$
values of $n$ we have $\norm{\tau-(\theta_i+n)\xi/p}_\T\ll D_i/M$
by the geometric sum. Apply \eqref{eq:linear} with length
$R$, using $D_i^2=o(M),o(R)$. This gives
\[
             1\le q\ll D_i,\qquad
                  \norm{q\xi/p}_\T\ll D_i^3/(MR).
\]
Consequently for a sufficiently large absolute constant $C$
the multiplier
\[
   \Phi_i(t)=2\sum_{1\le q\le C D_i}
          \left(1-\frac{\norm{qt}_\T}{C D_i^3/(MR)}\right)_+
\]
on $\T$, evaluated at $t=\xi/p$, is at least one whenever $\wh\mu_i(\tau,\xi)>1/D_i$.

Each triangle before dilation is the normalized autocorrelation
on the circle of an interval, so its Fourier coefficients are
nonnegative and have sum one. At $q\xi/p$ the same series
gives the transform of a probability on the horizontal group
$\{0\}\times\F_p$, by grouping multiples of $q$ modulo $p$.
Thus $\xi\mapsto\Phi_i(\xi/p)$ is the transform of a positive horizontal
measure of mass $O(D_i)$. Convolve $\mu_i$ with this measure
to obtain $\mu_i'$. We have pointwise
\[
                    \wh\mu_i\le\wh\mu'_i+1/D_i .
\]
In the box replace the laws in order $1,2,3$. For fixed other
steps, the average over the base at the step in question
is an autocorrelation of a $1$-bounded function. By Parseval
the replacement gives an upper bound with additive error
at most $1/D_i$. The other measures are positive, so after
integration the total error is
\[
             O(D_1^{-1}+D_1/D_2+D_1 D_2/D_3)=O(D^{-1}).
\]

\subsect{Completing four frequencies}
For each step retain the first coordinate $h_i$ with its
original probability law, of point masses $O(1/M)$.
Conditionally, the second coordinate is integrated against
the original conditional law convolved with the measure
of transform $\xi\mapsto\Phi_i(\xi/p)$. Open all eight Fourier series in the
second coordinate. Put $m_\omega=m+\omega\cdot h$,
$t_\omega=\xi_\omega/p$ for the chosen frequency at each
vertex, and $e_\omega=(-1)^{|\omega|}$. In a nonzero term
all the $m_\omega$ lie in $I$, with no wrap. Averaging over
the base in the second coordinate imposes
\begin{equation}\label{eq:total}
                     \sum_\omega e_\omega t_\omega=0\quad\text{in }\T .
\end{equation}
The conditional factor from step $i$ has modulus at most
$\Phi_i(\sum_{\omega_i=1}e_\omega t_\omega)$.
Expanding the three upper bounds reduces us to
\begin{equation}\label{eq:face}
  \norm{\sum_{\omega_i=1}e_\omega t_\omega-a_i/q_i}_\T
        \ll D_i^3/(MR),\qquad 1\le q_i\le C D_i,\quad a_i\bmod q_i .
\end{equation}
Here we dropped $1/q_i$ in the radius.
There are $O(\prod_i D_i^2)=O(D^{14})$ choices of fractions.

Fix the fractions. The matrix of the four sums in
\eqref{eq:total}--\eqref{eq:face} has columns
$e_\omega(1,\omega_1,\omega_2,\omega_3)^t$. The two sets
\[
             A=\{000,100,010,001\},\qquad B=\{110,101,011,111\}
\]
each give a unimodular matrix. For $A$ this follows by
subtracting the first column after removing the signs,
and for $B$ by reflection of the cube. Thus fixing either
tetrahedron locates each of the four remaining frequencies
in an arc of length $O(D^{12}/(MR))=o(1/M)$.
By \eqref{eq:support}, frequencies in a row $m_\omega$ lie
within $4S/(m_\omega N)$ of fractions with denominator
$m_\omega$. The short arc meets at most one such cluster.
It contains $O(S)$ possible frequencies since $p\asymp MN$.

There are therefore $O(S^4)$ completions in either direction.
Apply Cauchy's inequality on the set of compatible pairs
of tetrahedra, separating the four factors on $A$ from the
four on $B$. For fixed rows the sum of the products of moduli
is at most a constant times
\begin{equation}\label{eq:tetraCS}
 S^4\left(\sum_{\substack{\xi_A\ {\rm admitting}\\{\rm a\ completion}}}
          \prod_{\omega\in A}|\wh U_{m_\omega}(\xi_\omega)|^2
       \right)^{1/2}.
\end{equation}
Indeed on $B$ we may sum the squares without restriction at
cost at most one by Parseval. The existence of a completion
is essential on $A$.

\subsect{Testing a single face}
By \eqref{eq:total} the first constraint of \eqref{eq:face}
also holds on the opposite face with the fraction negated.
In this face write $a=m_{000},x=m_{010},y=m_{001}$ and
$d=m_{011}=x+y-a$. For the three vertices in $A$ put
\[
       \alpha=q_1t_{000},\qquad \xi=q_1t_{010},\qquad \zeta=q_1t_{001}.
\]
By the window at $d$ and the face constraint,
\[
  \norm{d(\xi+\zeta-\alpha)}_\T\ll q_1 S/N+q_1D^3/R\le Z/M,
                            \qquad Z=D^{32}/C ,
\]
where $C\ge1$ is as in \eqref{eq:face}.
We have $M\ge Z^{100}$ and $4q_1 S\le Z$.

In averaging \eqref{eq:tetraCS}, take the average under
the square root by Cauchy's inequality. The four rows of
$A$ have point masses $O(M^{-4})$ per quadruple, since they
determine $m,h_1,h_2,h_3$. Thus we can sum the rows
independently. The row at $100$ costs at most one in
normalized average. On the other three rows take the
measures with masses $|\wh U_{m_\omega}(\xi_\omega)|^2$
pushed forward by $t\mapsto q_1 t$. They have mass at
most one and satisfy the windows of Corollary~\ref{cor:triple}
with $b=0$. Hence the remaining average is $O(D^{-32})$
except for frequencies with
\[
               \norm{q\zeta}_\T\le Z^{87}/M^2,\qquad 1\le q\le Z^{37}.
\]
In this case the centred representative of $q\zeta$ times
$y$ has modulus $\le2Z^{87}/M=o(1)$.
By \eqref{eq:support} its distance to an integer is at most
$4q q_1 S/N$. Thus
\[
              \norm{q q_1 t_{001}}_\T\le 4q q_1 S/(MN),\qquad
              qq_1\le C D Z^{37}\le D^{1185}.
\]
This costs $O(\mathcal E(U))$ in the average under the
square root. Return to \eqref{eq:tetraCS}, sum over the
fractions and add the replacement errors. This proves
\eqref{eq:tetra}.
\end{proof}

\section{Three slopes at a product spacing}\label{sec:products}

We prove Theorem~\ref{th:bil}. We follow Pei
\cite[\S4]{Pei} in reducing the bilinear estimate to
control of a moving frequency window. For related estimates
on product increments see \cite[Lemma~5.3]{PelPre}
and \cite[Corollary~3.6]{GrTeLinear}. In our application
the same $m$ occurs in both the increment and the window.

Use the notation of Section~\ref{sec:tetrahedra}. Let $g$ be
$1$-bounded on $\F_p$ with $\norm g_{\Gowers^2}\le X^{-c}$.
For $\ell\in\F_p^\times$, $m\in I$ and $h\in[-2N,2N]\cap\Z$
write
\[
           G_{m,h}(x)=g(x+\ell m h)\ov{g(x)},\qquad B=D^{33}.
\]
The centres $b_h\in\T$ are arbitrary.

\begin{lem}\label{lem:spread}
We have
\begin{equation}\label{eq:spread}
     \E_{h,m}\sum_{\norm{m\xi/p-b_h}_\T\le S/N}
                    |\wh G_{m,h}(\xi)|^2\ll S^{-1}.
\end{equation}
\end{lem}

\begin{proof}
\subsect{Projecting to packets}
Define $V=V_h$ on $K$, zero off $I$, by
\[
   \wh V_m(\alpha)=
    \big(1-\norm{m\alpha/p-b_h}_\T/(2S/N)\big)_+\wh G_{m,h}(\alpha).
\]
The unshifted triangle has nonnegative Fourier coefficients
of sum one. Translating its centre preserves their moduli,
so the multiplier acts by translations of total absolute
weight one. Thus $|V|\le1$. In particular
$U=\Delta_y V$ satisfies \eqref{eq:support} and $|U|\le1$.

Write $Q_0=D^{1185}$ and $Z=B^4$. For $q\le Q_0$ dividing
$m$, put $u=m/q$, $M'=M/q$. A packet consists of
frequencies that are close after multiplication by $q$.
Use the largest mass of such a packet in the row,
\begin{equation}\label{eq:packet}
  W(q,m,h)=\max_{\alpha:\wh V_m(\alpha)\ne0}
       \sum_{\norm{q(\beta-\alpha)/p}_\T\le4S/(M'N)}
                                |\wh V_m(\beta)|^2,
\end{equation}
with an empty maximum taken to be zero. We claim
\begin{equation}\label{eq:peaks}
        \E_{h,m}\sum_{q\le Q_0,\ q\mid m} W(q,m,h)
                                  \ll B^{-1}\log X .
\end{equation}

Fix $q,h$. On each nonempty row $m=qu$ take a maximizing
$\alpha$ and set $f(u)=q\alpha/p\bmod1$. Its window becomes
\[
                  \norm{u f(u)-b_h}_\T\le 2S/N.
\]
We have $M'\ge Z^{170}$ since
\[
           (1185+132\cdot170)520<8\cdot2\cdot10^6 .
\]
First keep only the chosen rows such that
\begin{equation}\label{eq:packetminor}
           \norm{v f(u)}_\T>Z^{43}/(M'N)
                              \quad(1\le v\le Z^{37}).
\end{equation}
On the group of Section~\ref{sec:separation} with $M'$ in
place of $M$, define $P$ by
\[
 \wh P_u(\beta)=
 \big(1-\norm{q\beta/p-f(u)}_\T/(8S/(M'N))\big)_+
                         \wh G_{qu,h}(\beta)
\]
on the retained rows, zero elsewhere. Again $P$ is
$1$-bounded. Its correlation with $G_{qu,h}$ on each such
row is at least half the mass in \eqref{eq:packet}, by Parseval.

If the mean of the retained masses over all $u\sim M'$
were $\gg B^{-1}$, the average of $P_u(x)\ov{G_{qu,h}(x)}$
on the group would be $\gg B^{-1}$. Off the interval use the
same formula for $G$ with the specified representatives.
Average over translations along $(1,0)$ of length uniform
in $[1,T']\cap\Z$, $T'=\lfloor M'/400\rfloor$, and apply
Cauchy's inequality to remove $g(x)$. Open the square and
remove the translated copies of $g(x+\ell quh)$ by the
same procedure along $(1,-\ell qh)$. These translations do
not wrap in the first coordinate on the support of the
copies of $P$, since $2T'<M'/2$. Thus the box of $P$
with these two entries is $\gg B^{-4}$.

A nonzero contribution from a parallelogram of rows requires
four frequencies with exact alternating sum zero in $\F_p$,
by Fourier inversion in $x$. Multiplying by $q/p$ we see that
their four centres satisfy \eqref{eq:para} with error at
most $32S/(M'N)\le Z/(M'N)$. Each contribution has modulus
at most one before weighting by the row probabilities.
Both first-coordinate steps have masses at most $1/T'$
and the base is uniform. Thus there are $\gg(M')^3/Z$
such triples, contradicting Corollary~\ref{cor:para} and
\eqref{eq:packetminor}. We have proved $O(1/B)$ for the
mean at fixed $q,h$. The proportion of multiples of $q$
is $O(1/q)$, giving the required sum in this case.

\subsect{The remaining packets}
For centres failing \eqref{eq:packetminor}, every frequency
in the packet belongs to the common set
\[
 \mathcal L=\{\beta\in\F_p:\norm{vq\beta/p}_\T\le Z^{44}q/X
             \text{ for some }1\le q\le Q_0,\ 1\le v\le Z^{37}\}.
\]
Indeed $Z^{43}+4vS\le Z^{44}$. As $vq<p$, the set has
cardinality $O(Q_0^2 Z^{81})$ by counting on the grid.
For any fixed $\xi$,
\begin{equation}\label{eq:one}
    \E_{h,m}|\wh G_{m,h}(\xi)|^2
                      \ll N^{-1}+X^{-4c+o(1)} .
\end{equation}
Indeed $h=0$ costs $O(1/N)$. Otherwise $\ell m h=y$ in
$\F_p$ gives $X^{o(1)}$ pairs for each $y$ by counting
integer products and their divisors. Fourier inversion and
Cauchy's inequality give
\[
  \E_y|\wh{\Delta_y g}(\xi)|^2
   =\sum_\alpha|\wh g(\alpha)|^2|\wh g(\alpha-\xi)|^2
   \le\norm g_{\Gowers^2}^4 ,
\]
where $\Delta_y g(x)=g(x+y)\ov{g(x)}$.

Even counting each packet frequency up to $\tau(m)$ times,
\eqref{eq:one} and $|\wh V_m|\le|\wh G_{m,h}|$ give
$O(1/B)$ for this part of \eqref{eq:peaks}, since
$4c\le1/2$ and
\[
           (2\cdot1185+132\cdot81+33)520 <4\cdot2\cdot10^6.
\]
This completes the proof of \eqref{eq:peaks}.

\subsect{A difference along the second coordinate}
We now sum on the frequencies in $\cR$ for a horizontal
difference. In this calculation $M'$ always denotes $M/q$
for the denominator under consideration. We claim
\begin{equation}\label{eq:massdiff}
   \E_{h,\,|y|\le8MR}\mathcal E(\Delta_y V_h)\ll D^{-32}.
\end{equation}
For fixed $h,m,\xi$ we have
\[
   \wh{(\Delta_y V)}_m(\xi)=
      \sum_\alpha\wh V_m(\alpha)\ov{\wh V_m(\alpha-\xi)}
                         e_p(\alpha y).
\]
Its mean square over $|y|\le8MR$ is at most
\[
                O\left(S\log(2M)\sum_\alpha|\wh V_m(\alpha)|^2
                                |\wh V_m(\alpha-\xi)|^2\right).
\]
Indeed the frequencies $\alpha/p$ are grouped in arcs
of radius $2S/(mN)$ around $(b_h+j)/m$, $j\bmod m$, with
$O(S)$ points per arc. For two centres at circular distance
$j'/m>0$ the geometric average is $O(1/j')$, since
$MR\gg M$. For the same arc use one. The row sum of moduli
of the resulting matrix is $O(S\log(2M))$. Apply
$2|uv|\le |u|^2+|v|^2$ to the product coefficients.

For each row, a frequency in $\cR$ satisfying \eqref{eq:support}
lies within $4S/(MN)$ of some reduced $j/q$ with
$q\le D^{1185}$. Hence $\norm{mj/q}_\T\le12S/N<1/q$,
so $q\mid m$. For each $\alpha$ in the support,
the frequency $\beta=\alpha-\xi$ satisfies
$\norm{q(\beta-\alpha)/p}_\T\le4S/(M'N)$. Hence the sum
of $|\wh V_m(\alpha-\xi)|^2$ over these $\xi$ is bounded
by the sum of \eqref{eq:packet} over $q\le Q_0$ dividing
$m$. Use Parseval in $\alpha$ and \eqref{eq:peaks}. The
left side of \eqref{eq:massdiff} is
\[
                \ll S(\log X)^2 B^{-1}\ll D^{-32}.
\]
Here the zero centre after taking a difference is important.

\subsect{The entire window}
Write $C_h=\E_K V_h(m,x)\ov{G_{m,h}(x)}$. This is real and
nonnegative, and by Parseval it bounds the inner mean of
\eqref{eq:spread} up to an absolute factor. For $1\le n\le R$,
\[
   \norm{V_h(m,\cdot+nm)-e(nb_h)V_h(m,\cdot)}_2
                                \ll RS/N\le S^{-2}.
\]
Translate the correlation by $nm$ in $x$ and replace the
translated $V_h$ using this estimate. The two slopes on
the copies of $g$ are now $n,n+\ell h$. Applying the two
Cauchy inequalities used on $P$, now with steps of length
up to $T$ in the original group, and averaging over $n$ gives
\[
            \B_2(V_h)\ge(C_h-O(S^{-2}))_+^4
\]
with $\theta=\ell h$, $\theta'=0$ in
Section~\ref{sec:separation}. By \eqref{eq:massdiff},
Proposition~\ref{prop:tetra} and Jensen's inequality,
\[
     \E_{h,\,|y|\le8MR}\B_3(\Delta_y V_h)
                 \ll D^{-1}+D^{14}S^4D^{-16}\ll D^{-1}.
\]
Using Lemma~\ref{lem:shifts} and Jensen again yields
\[
        \E_h C_h\ll S^{-2}+(R^{-2}+D^{-1/2})^{1/256}\ll S^{-1}
\]
since $520/2>256$. This proves \eqref{eq:spread}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:bil}]
Relabel so that $\norm{f_3}_{\Gowers^2}\le X^{-c}$.
Let $J=(N,2N]\cap\Z$, $J_h=J\cap(J-h)$ and $d=c_3-c_2$.
Use Cauchy's inequality in $n$ to remove $\beta$. Open the
square with $m,m'$ and translate the two variables $x,x'$
by $-c_1mn,-c_1m'n$. The factors of index one and the two
short weights are independent of $n$. Remove them by
Cauchy's inequality in $m,m',x,x'$ and open the square
in $n,n+h$. Thus the fourth power of the left side of
\eqref{eq:bil} is at most a constant times
\[
       \E_{h,m,m'}\abs{\frac1N\sum_{n\in J_h}
                      L_{m,h}(n)\ov{L_{m',h}(n)}},
\]
where by Fourier inversion
\[
 L_{m,h}(n)=\sum_\xi
    \wh{\Delta_{(c_2-c_1)mh} f_2}(-\xi)
    \wh{\Delta_{(c_3-c_1)mh} f_3}(\xi)e_p(dm\xi n).
\]
These coefficients have sum of moduli at most one by
Parseval. The geometric sum bounds the terms with
$\norm{d(m\xi-m'\xi')/p}_\T>S/N$ by $O(S^{-1})$ in total.
For the others fix $h,m',\xi'$ and apply Cauchy's inequality
in $m,\xi$. This leaves the square root of the mean mass of
the second transform in the window centred at $dm'\xi'/p$.
Maximize over the centre before summing the primed
coefficients. In Lemma~\ref{lem:spread} use
$g=f_3(d\,\cdot)$, $\ell=(c_3-c_1)/d$ and frequency $d\xi$.
The centres can be chosen separately for each $h$, and
dilation preserves the norm. This bounds the fourth power
by $O(S^{-1/2})$ and proves the theorem.
\end{proof}

\section{A model for a convolution}\label{sec:model}

We use the model of \cite[\S4]{Column}, giving its two expansions
for the parameters needed here. A bilinear convolution may have
large Fourier coefficients near
small rationals. We retain those frequencies while averaging in
the logarithm of the variable. This gives two descriptions of
the same function. The additive one will be useful in the
progressions. In the multiplicative one we will have a bound
on the total mass for each divisor separately.

Throughout Sections~\ref{sec:model}--\ref{sec:uniformity}
the scale $X$ denotes the length of the convolution. We will
take $X=M$ in Section~\ref{sec:twists}. Fix $\gamma=1/5$ and let
\[
  C(n)=\sum_{uv=n}\alpha_u\beta_v,\qquad
  u\sim U,\quad v\sim V,\quad UV=X,\quad
  \min(U,V)\ge X^\gamma
\]
with $|\alpha_u|,|\beta_v|\le X^{o(1)}$. Put
\begin{equation}\label{eq:modelrange}
     b_0=1/600,\qquad R=X^{b_0},\qquad T=R^2.
\end{equation}
Let $\Psi\in C_c^\infty((1/2,5))$ be one on $[1,4]$,
$W_0\in C_c^\infty((-1,1))$ with $W_0(0)=1$, and put
\[
 K(w)=\int_{-1}^1 W_0(t)e(tw)\,\dd t,\qquad K_T(w)=T K(Tw).
\]
Write $\mathfrak c_j(n)=\sum_{h\bmod j}^{*} e_j(hn)$ for the Ramanujan
sum, where the star restricts to the units. For $n>0$ define
\begin{equation}\label{eq:model}
 G(n)=\Psi(n/X)\sum_{j\le R}\sum_{y\ge1}
       \frac{C(y)}{y} \mathfrak c_j(n-y) K_T(\log(n/y)),
\end{equation}
and set $G(n)=0$ for $n\le0$. Use
$\widehat f(\theta)=\sum_n f(n)e(-n\theta)$ on $\T$.

\begin{prop}\label{prop:model}
For any prime $4000X<P_0<8000X$ we have
\begin{align}
  \norm G_\infty &\le X^{o(1)},&
  \norm{\widehat C-\widehat G}_\infty
                      &\le X^{1+o(1)}R^{-1/2},\label{eq:basicmodel}\\
  \norm{C-G}_{\Gowers^3(\F_{P_0})}&\ll X^{-c_*}\label{eq:modelU}
\end{align}
where $c_*=3\cdot10^{-12}$. Both Fourier and Gowers
estimates also hold upon restriction of both functions to an
arbitrary interval, with an additional factor $O(\log X)$
allowed in \eqref{eq:modelU}.
\end{prop}

We give the proof of \eqref{eq:basicmodel} here and prove
\eqref{eq:modelU} in Section~\ref{sec:uniformity}.
The interval assertion follows by expanding the indicator
on the support in additive characters, at cost $O(\log X)$
in Fourier $\ell^1$ or $L^1$. Modulation by a character
preserves the $\Gowers^3$ norm.

\subsect{Fourier approximation}
For $X\le y\le 4X$ set
\[
 D_y(\theta)=\frac1y\int_0^\infty
       \Psi(v/X)K_T(\log(v/y))e(-\theta v)\,\dd v,\qquad
 E_y(\theta)=e(y\theta)D_y(\theta).
\]
For every fixed integer $B\ge1$ we have
\begin{align}
 |D_y(\theta)|&\ll_B (1+X|\theta|/T)^{-B},\notag\\
 |E_y(\theta)|+y|\partial_y E_y(\theta)|&\ll1,\qquad
 E_y(\theta)=1+O((1+X|\theta|)/T).\label{eq:arch}
\end{align}
For the first bound the weight including $1/y$ has $B$th
derivative of $L^1$ norm $O_B((T/X)^B)$, by the rapid decay
of $K$ and its derivatives. Integrate by parts. For the
second, substitute $w=T\log(v/y)$ to get
\[
 E_y(\theta)=\int_\R K(w)\Psi(y e^{w/T}/X)e^{w/T}
                  e(-\theta y(e^{w/T}-1))\,\dd w.
\]
On the support $e^{w/T}$ is between two positive constants.
On the oscillatory factor the operator $y\partial_y$ equals
$T(1-e^{-w/T})\partial_w$. Integration by parts in $w$ and
$T|1-e^{-w/T}|\ll|w|$ give the uniform derivative bound.
The approximation by one follows from $\int K=1$,
$\Psi(y/X)=1$ and the mean value theorem.

Expand $\mathfrak c_j$ and use Poisson summation in $n$. The part of
$\widehat G(\xi)$ for a reduced fraction $h/j$, $j\le R$, is
\begin{equation}\label{eq:poismodel}
    \sum_{\theta\in \xi-h/j+\Z}
           \sum_y C(y)e(-y\xi)E_y(\theta).
\end{equation}
At most one fraction and lift have $|\theta|\le R^3/X$
by separation. The total of the others is
$\ll_B X^{1+o(1)} R^{2-B}$ by \eqref{eq:arch} for $B>1$.
If there is a lift with $|\theta|\le2R/X$, its term
reproduces $\widehat C(\xi)$ within $O(X^{1+o(1)}/R)$.
Otherwise take a reduced approximation $h/d$ to $\xi$ by
Dirichlet's theorem with $d\le\lfloor X/R\rfloor$ and error
at most $1/(d\lfloor X/R\rfloor)$. Then $d>R$.
For any $Z'$ a Cauchy inequality in $v$ gives
\begin{align*}
 \abs{\sum_{y\le Z'} C(y)e(-y\xi)}^2
  &\les X\left(V+\sum_{1\le h'\le2U}
                      \min\{V,\norm{h'\xi}_{\T}^{-1}\}\right)\\
  &\les X^2(U^{-1}+V^{-1}+d^{-1}+d/X).
\end{align*}
Here $\norm{\cdot}_{\T}$ is distance to the nearest integer.
The conditions $uv,u'v\le Z'$ intersect the dyad in an
interval in $v$. The points $h'\xi$ on any interval of
length $d/2$ are separated by at least $1/(2d)$ modulo one,
giving $O(V+d\log(2d))$ on that interval. This bounds
$\widehat C$ and, by partial summation using \eqref{eq:arch},
the possible remaining lift in \eqref{eq:poismodel}.
This proves the Fourier estimate.

\subsect{The multiplicative expansion}
We claim that for $n>0$
\begin{equation}\label{eq:mellin}
 G(n)=\Psi(n/X)\sum_{\substack{l\le R\\l\mid n}}
      \sum_{d\le R/l}\sum_{\chi\bmod d}^{*}
      \int_{-T}^T B_{l,\chi}(t)\chi(n/l)e(t\log n)\,\dd t
\end{equation}
for coefficients satisfying
\begin{equation}\label{eq:mass}
 \sup_{l\le R}\ \sum_{d\le R/l}\sum_{\chi\bmod d}^{*}
          \int_{-T}^T |B_{l,\chi}(t)|\,\dd t\le X^{o(1)}.
\end{equation}
The star here denotes primitive characters, including the
character of conductor one. This proves the pointwise bound
in \eqref{eq:basicmodel} by the divisor bound. The same holds
after any measurable restriction on the parameters in
\eqref{eq:mellin}.

For $j=dr$ and a primitive $\chi\bmod d$, put
$F_{j,\chi}(n)=\sum_{h\bmod j}^{*}\chi(h)e_j(hn)$.
Character orthogonality on the units of $j$ gives
\[
 \mathfrak c_j(n-y)=\frac{1}{\ph(j)}
     \sum_{dr=j}\sum_{\chi\bmod d}^{*}
                   F_{j,\chi}(n)\ov{F_{j,\chi}(y)}.
\]
Möbius inversion of $(h,r)=1$ and the Gauss sum give
\begin{equation}\label{eq:gauss}
 F_{dr,\chi}(n)=\tau(\chi)\!\!
      \sum_{\substack{l\mid r\\l\mid n}}
          l\mu(r/l)\chi(r/l)\ov{\chi(n/l)}.
\end{equation}
Indeed after writing $h=(r/l)h'$ the sum over $h'\bmod dl$
vanishes unless $l\mid n$, when it equals
$l\tau(\chi)\ov{\chi(n/l)}$. Here $|\tau(\chi)|^2=d$,
also for $d=1$. The argument allows $(d,r)>1$.

Use \eqref{eq:gauss} on both sides and insert
$K_T(\log(n/y))=\int_{-T}^T W_0(t/T)e(t\log n-t\log y)\,\dd t$.
Reindex by conjugation on the $n$ side. To prove
\eqref{eq:mass} it suffices to bound, for fixed $l$,
\begin{equation}\label{eq:masssum}
 \sum_{\substack{r\le R\\l\mid r}}
 \sum_{d\le R/r}\frac{dl}{\ph(dr)}
 \sum_{e\mid r}e\sum_{\chi\bmod d}^{*}\int_{-T}^T
   \abs{\sum_{e\mid y}\frac{C(y)}y \chi(y/e)e(-t\log y)}\,\dd t .
\end{equation}

\subsect{Two applications of the hybrid large sieve}
For $TR^2\ll L\le 4X$ and $|a_n|\le X^{o(1)}$,
\begin{equation}\label{eq:hybrid}
 \sum_{d\le R}\sum_{\chi\bmod d}^{*}\int_{-T}^T
 \abs{\sum_{n\sim L}\frac{a_n}{n}\chi(n)e(-t\log n)}^2
                   \dd t \le X^{o(1)} .
\end{equation}
To see this, take a moving interval of length $1/(3T)$
in $\log n$. Its Fourier transform has modulus $\gg 1/T$
on $[-T,T]$. By Plancherel it suffices to integrate the
squared character sums in the moving interval over its
position and multiply by $O(T^2)$. The multiplicative large
sieve \cite[Theorem~7.13]{IK} there costs $O(R^2+L/T)$
times the sum of squared coefficients. Each $n$ enters for
a length $1/(3T)$, proving \eqref{eq:hybrid}.

In the innermost sum of \eqref{eq:masssum} write $y=uv$,
$e_1=(u,e)$ and $e_2=e/e_1$. Then $u=e_1u'$, $v=e_2v'$
and $(u',e_2)=1$. This encodes $e\mid uv$ exactly and
$\chi(y/e)=\chi(u')\chi(v')$. Both new lengths are at least
$X^\gamma/R\gg TR^2$. Incorporate $(u',e_2)=1$ into the
first coefficient. By Cauchy's inequality in $d,\chi,t$
and \eqref{eq:hybrid}, the sum of integrals of the absolute
value over all $d\le R/r$ and primitive characters is
$\le X^{o(1)}/e$, including the $\tau(e)$ choices and the
factor $1/e$ in $1/y$. Since $d/\ph(dr)\les1/r$,
\eqref{eq:masssum} is
$\les\sum_{r\le R,\ l\mid r}l/r\les1$. This proves
\eqref{eq:mass}.

\section{Two insertions in a cube of order three}\label{sec:uniformity}

Put $F=C-G$ on $\cH=\F_{P_0}$ via the centred representatives.
Here the Fourier transform on $\cH$ is normalized. By
\eqref{eq:basicmodel} and the divisor bound,
$\norm F_\infty\le X^{o(1)}$ and
\[
       \norm F_{\Gowers^2}^4
           =\sum_\xi|\wh F_\cH(\xi)|^4
           \le\norm{\wh F_\cH}_\infty^2\E|F|^2
           \le X^{-b_0+o(1)} .
\]
In particular $\norm F_{\Gowers^2}\le X^{-\kappa}$ with
$\kappa=1/2500<b_0/4$ for large $X$. Set
\[
  \cU_j(B;F)=\E_{x,h} B(x)
       \prod_{0\ne\omega\in\{0,1\}^j}
               \cc^{|\omega|}F(x+\omega\cdot h).
\]
Since $\norm F_{\Gowers^3}^8=\cU_3(C;F)-\cU_3(G;F)$, we
must handle two different functions at the origin.

\subsect{The convolution}
As in Pei \cite[Lemma~5.10]{Pei}, set $x=uv$, $y=x+h_1$
and $w_i=h_i-h_1$, so $w_1=0$. For fixed $w$ a vertex
of weight $k>0$ has argument
\[
                  k\left(y+\frac{1-k}{k}uv\right)+\omega\cdot w .
\]
Group by $k$. The three slopes are $0,-1/2,-2/3$ and the
last group has just one translate and dilate of $\ov F$.
It has the same $\Gowers^2$ norm as $F$. Normalize the
functions and weights by $X^{o(1)}$ majorants at least one.
The change of averages costs $UV/P_0$.
Apply Theorem~\ref{th:bil} with $c=\kappa$, $\gamma=1/5$,
$p=P_0$ and the shorter of $U,V$ first, obtaining
\begin{equation}\label{eq:cinsert}
           |\cU_3(C;F)|\les X^{-\eps/8},\qquad
                   \eps=\frac{1}{5\cdot10^9} .
\end{equation}

\subsect{The model}
Let $Z=X^{\kappa/4}$, and write $G=B+G_{\rm high}$ according
as $\max(d,|t|)$ in \eqref{eq:mellin} is below $Z$ or
at least $Z$. Lemma~\ref{lem:high} in Appendix~\ref{sec:cubes}
and Gowers--Cauchy--Schwarz give
\[
 |\cU_3(G_{\rm high};F)|
   \le\norm{G_{\rm high}}_{\Gowers^3}\norm F_{\Gowers^3}^7
               \les X^{-\kappa/(4\cdot48\cdot8\cdot7^2\cdot4)} .
\]
For the small parameters, the divisor $l$ in \eqref{eq:mellin}
can still be large. We use the mixed cube and Fourier envelope
method of \cite[Lemmas~5.7 and~5.9]{Pei}, as in
\cite[\S6]{Column}. Put
\[
       a(\xi)=\max_{y\in\cH}|(\Delta_y B)^\wedge_\cH(\xi)|,\qquad
                           \mathcal M=\sum_\xi a(\xi)^2.
\]
Separate the cube into two faces normal to the third direction.
At fixed first two increments the two base points of these
faces are independent. Cauchy's inequality in the increments
and opening the square on the face containing $B$ give
\[
 |\cU_3(B;F)|^2\le
 \norm F_{\Gowers^3}^8\E_y|\cU_2(\Delta_y B;\Delta_y F)|.
\]
By Fourier inversion the last average is at most
\[
  \E_y\sum_\xi a(\xi)|(\Delta_y F)^\wedge_\cH(\xi)|^3
        \le \mathcal M^{1/2}\norm F_{\Gowers^2}^2
                                        \norm F_{\Gowers^3}^4.
\]
Indeed use Cauchy's inequality and
$\E_y|(\Delta_y F)^\wedge_\cH(\xi)|^2\le\norm F_{\Gowers^2}^4$
as in \eqref{eq:one}. It remains to show
\begin{equation}\label{eq:envelope}
                           \mathcal M\les Z^6 .
\end{equation}

In $\Delta_y B$ the two shifts are $0$ and the centred
representative of $y$. In a nonzero product both arguments
are in $[X/2,5X]$, so their difference is already centred.
Expand each factor $\ind_{l\mid n}\chi(n/l)$ on at most
$d\le Z$ classes modulo $ld$. Together the two conditions are
incompatible or give a class modulo
$m=\lcm(l_1d_1,l_2d_2)\le R^2$. The smooth weights in the
product have total variation $O(1+Z)$ on the common interval.
At fixed $m$ the pair of divisors $l_1,l_2$ has at most
$\tau(m)^2$ possible values. For each pair use
\eqref{eq:mass} to sum the absolute values over the other
parameters. Expanding one class and summing by parts gives
\[
  a(\xi)\les Z^3\sum_{m\le R^2}\frac1m\sum_{b\bmod m}
                  \frac1{1+X\norm{\xi/P_0-b/m}_\T}.
\]
After reduction the weight of $u/q$ is $O((\log X)/q)$.
These fractions are separated by at least $R^{-4}>1/X$.
The sum of the kernel over fractions at each $\xi$, and over
$\xi$ at each fraction, is $O(\log X)$. Weighted Cauchy
therefore bounds the sum of squares without the prefactor by
$O((\log X)^4\sum_{q\le R^2}\ph(q)/q^2)$. This proves
\eqref{eq:envelope}.

Consequently $|\cU_3(B;F)|\les X^{-\kappa}Z^{3/2}\le X^{-\kappa/2}$.
The weakest saving is in \eqref{eq:cinsert}.
Since $\eps/64>3\cdot10^{-12}$, taking the eighth root
and absorbing the subpower loss proves~\eqref{eq:modelU}.

\section{The same complement in the periodic model}\label{sec:twists}

We return to the parameters of \eqref{eq:rawcost}.
For a unit $a$ modulo $q$ let
\[
 P_{q,W}(l;a)=\frac{1}{\ph(q)}
   \sum_{\substack{\chi\bmod q\\ \cond(\chi)\le W}}
               \ov{\chi(a)}\chi(l).
\]
Here $\cond(\chi)$ is the conductor and all characters vanish
off the units. The term $P_{q,1}$ is the coprime average.
A nonprincipal character of small conductor can have constant
product on a progression. For arbitrary coefficients we first
remove all such characters.

\begin{thm}\label{th:central}
Fix an integer $a\ne0$. Let $M=UV$, $\min(U,V)\ge M^{1/5}$ and
\begin{equation}\label{eq:room}
     Y^{1-12\eta/5}\ll M,N,Q\ll Y^{1+12\eta/5},\qquad MN\asymp Y^2 .
\end{equation}
Let $\alpha_u,\beta_v,\xi_n$ be supported on $u\sim U,v\sim V$,
$n\sim N$, bounded by a fixed power of the divisor function of
their arguments. Put $b_0=1/600$, $W=M^{b_0/10}$. Then
\begin{equation}\label{eq:central}
 \sum_{\substack{q\sim Q\\(q,a)=1}}
 \abs{\sum_{u,v,n} \alpha_u\beta_v\xi_n
       \big(\ind_{uvn\equiv a\bmod q}-P_{q,W}(uvn;a)\big)}
                       \ll Y^{2-\eta}.
\end{equation}
The constant can depend on $a$, the divisor bound and
the constants in \eqref{eq:room}.
\end{thm}

For a sequence $f$ on $r\sim R'$ use the interval
Siegel--Walfisz condition
\begin{equation}\label{eq:sw}
 \abs{\sum_{\substack{r\in I\\(r,h)=1}}
 f(r)\left(\ind_{r\equiv b\bmod d}-\frac{\ind_{(r,d)=1}}{\ph(d)}\right)}
         \ll_A \tau(h)^B R'(\log R')^{-A}
\end{equation}
for some fixed $B$, all $A>0$, all $h,d\ge1$, $(b,d)=1$
and intervals $I\subset(R',2R']$.

\begin{cor}\label{cor:sw}
If one sequence in Theorem~\ref{th:central} satisfies
\eqref{eq:sw} on its own scale, we can replace $P_{q,W}$ by
$P_{q,1}$ in \eqref{eq:central} with right side
$O_A(Y^2(\log Y)^{-A})$ for each $A>0$. The constant
may also depend on those in \eqref{eq:sw}.
\end{cor}

\begin{proof}[Proof of Theorem~\ref{th:central}]
Take $C=\alpha*\beta$ and $C=F+G$ from
Proposition~\ref{prop:model} with $X=M$ and a prime $P_0$
in the indicated interval. Such primes exist for large $M$.
Use both functions on $m\in(M,4M]$ only. Split this into
two dyads of lengths $M,2M$ as necessary. The strict margin
$12\eta/5<\nu$ in \eqref{eq:room} puts both in the range of
Proposition~\ref{prop:raw}. In particular $10(2M)<P_0<20000 M$.

\subsect{The uniform part and the projection}
Use \eqref{eq:raw} on $F$ after normalization by $Y^{o(1)}$
majorants at least one for both sequences. This is possible
since $M^{-c_*}\log M=o(Y^{-c})$ for $c$ in \eqref{eq:rawcost}.
The count costs $\les Y^{2-\sigma}$. For a character modulo
$q$ of conductor $d\le W$, write it as the inducing primitive
character times coprimality to $q$. Expand the latter by
M\"obius inversion and the primitive character on at most
$d$ classes. Each intersection is empty or a single class,
whose additive expansion has total absolute mass one.
By \eqref{eq:basicmodel}, with $R=M^{b_0}$,
\[
                 \abs{\sum_m F(m)\chi(m)}\les M d R^{-1/2}.
\]
There are at most $W\tau(q)$ characters in the projection.
Summing in $q$ with weight $1/\ph(q)$ and trivially in $n$
gives a cost $\les MN W^2 R^{-1/2}\ll Y^{2-\sigma}$.

For sequences $f,g$ on intervals of scales $M,N$ with
$\norm f_2\ll M^{1/2}(\log Y)^{B_0}$ and
$\norm g_2\ll N^{1/2}(\log Y)^{B_0}$ in counting measure,
the cost of conductors $D<d\le2D$, after taking absolute
values for each character, is
\begin{equation}\label{eq:ls}
 \ll (\log Y)^{O_{B_0}(1)}
       \left(\frac{MN}D+\sqrt{MN}D+M\sqrt N+N\sqrt M\right).
\end{equation}
Indeed, write $q=dj$ and insert coprimality to $j$ in
both sums. At fixed $j$, Cauchy's inequality and the
multiplicative large sieve \cite[Theorem~7.13]{IK} give
\[
 \ll \frac{\log Y}{Dj}
          \sqrt{(M+D^2)(N+D^2)}\norm f_2\norm g_2.
\]
We used $1/\ph(dj)\ll(\log Y)/(Dj)$. Summing on $j$ proves
\eqref{eq:ls}, also for any part of the conductor interval.
With pointwise bounds $Y^{o(1)}$ we may use $Y^{o(1)}$ in
place of the logarithmic factor. Thus on $G$ we can replace
$P_{q,W}$ by $P_{q,R}$ at cost $\les Y^{2-\sigma}$, as
$D\gg W\ge Y^{b_0/11}$ and $D\le R\le Y^{2b_0}$.

\subsect{A rational twist}
In \eqref{eq:model} we have $O(R^2)$ rational phases
$e_d(hm)$ with $d\le R$, $(h,d)=1$. At fixed $y$ the
weight $\Psi(m/M)K_T(\log(m/y))$ has supremum and total
variation $O(T)$, $T=R^2$, by the change of variable
$w=T\log(m/y)$. Also $\sum_y |C(y)|/y\les1$. Thus partial
summation costs $\les R^4$ to reduce to a single phase on a
common interval $J\subset(M,4M]$.

Assume $(n,q)=1$, since otherwise both expressions vanish.
The means in $m$ over a common period of
$e_d(hm)\ind_{mn\equiv a\bmod q}$ and $e_d(hm)P_{q,R}(mn;a)$
both equal
\begin{equation}\label{eq:zeromode}
              \frac1q\ind_{d\mid q}\,e_d(ha\ov n).
\end{equation}
The last factor is used only if $d\mid q$.
If $d\nmid q$ the lifts of each class modulo $q$ cancel.
Otherwise $e_d(hm)$ on the units modulo $q$ expands in
characters induced from $d$, all of conductor at most $R$.
Orthogonality gives \eqref{eq:zeromode}. In the projected
sum over $J$ the error from replacing the sum by the length
in integers times the mean is $O(R^3\tau(q)^2/\ph(q))$ for
each $n,q$. Indeed expand coprimality to $q$ as above. On the
multiples of each divisor the primitive twist times the
phase has period at most $R^2$ in the new variable.

Open the progression by additive orthogonality. After
subtracting \eqref{eq:zeromode} we have
\[
  \sum_{\substack{j\bmod q\\ \ell=dj-hq\ne0}}
    e_q(aj\ov n)\ \frac1q\sum_{m\in J}e(-\ell m/(dq)),
\]
using the lift for which $-dq/2<\ell\le dq/2$.
The inner weight is $O(d/|\ell|)$. Fix $\ell$ and allow
an arbitrary coefficient of modulus at most one on $q$
to realize the absolute values. All tests on $j=(\ell+hq)/d$
depend only on $q$. Take $v=(q,n)^t$ and prescribe a residue
of $w$ modulo $d$ as in Proposition~\ref{prop:complement}
with $\det(v,w)=-1$. We have
\begin{equation}\label{eq:liftphase}
            e_q(aj\ov n)=
             e\left(\frac{a\ell w_1}{dq}\right)e_d(ah w_1).
\end{equation}
Here $e_d(ah w_1)$ depends only on the two residues of $v$.
This use of the complement avoids separating out the part of
$q$ supported on primes dividing $d$, as was done in
\cite[\S7]{Column} before applying \cite[Theorem~1]{BC}.

Proposition~\ref{prop:complement} applies to the two coordinate
weights after extracting $O(d/|\ell|)$ and a factor $Y^{o(1)}$
from $\xi_n$. Indeed $\rho_2=1/112$, $\nu<\rho_2/16$ and
$1\le|a\ell|\ll_a dQ\le Y^{2-5\rho_2/2}$ for large $Y$.
After summing in $\ell$, the price per phase is
$\les dY^{2-\rho_2}$. Including the projection error and the
cost of partial summation, the contribution is
\[
   \les R^5Y^{2-\rho_2}+N R^7\ll Y^{2-\sigma},
             \qquad 5b_0(1+\nu)+\sigma<\rho_2 .
\]
This proves \eqref{eq:central} after absorbing the subpower losses.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sw}]
For conductors between $(\log Y)^{B_2}$ and $W$ use
\eqref{eq:ls} on $C,\xi$. Their norms have the required
bounds by divisor moments. Take $B_2$ sufficiently large
depending on $A$ and the fixed parameters.
For the remaining nonprincipal characters write $q=dj$,
$1<d\le(\log Y)^{B_2}$. Fix the other two variables and
apply \eqref{eq:sw} with $h=j$ against the primitive
character modulo $d$. Its mean vanishes. All three scales
are polynomial in $Y$, so after summing over the other
variables each character costs $O_L(d\tau(j)^B Y^2(\log Y)^{-L})$
for every fixed $L$. There are at most $d$ primitive
characters per $d$ and $1/\ph(dj)\ll(\log Y)/(dj)$.
The total is therefore
\[
 \ll_L Y^2(\log Y)^{1-L}
        \sum_{d\le(\log Y)^{B_2}}d
        \sum_{j\le Y^{1+\nu}}\tau(j)^B/j ,
\]
which suffices upon increasing $L$.
\end{proof}

\section{From central products to primes}\label{sec:primes}

We finish the proof of Theorem~\ref{th:primes}. Here $a\ne0$
is fixed. We adapt the selection of factors in
\cite[\S\S8--10]{Column}, using the convolution logarithm
and the rough factors of \cite[\S\S6--9]{Profiles}.
Only one partition into two central groups is needed.
Write
\[
  \delta=6\eta/5,\qquad \theta_0=11\eta/10,\qquad \eta=10^{-17},
\]
so $\eta<\theta_0<\delta$. Put
\[
  L=\log x,\qquad z=x^{0.16},\qquad
  z_0=\exp(L/(\log L)^3).
\]
Put $H(w)=\ind_{w>1}\ind_{P^-(w)>z}$,
where $P^-$ denotes least prime factor and $P^-(1)=\infty$.
For $x<w\le y\le2x$ write
\[
 D_q(f)=\sum_{x<w\le y} f(w)
       \left(\ind_{w\equiv a\bmod q}
                  -\frac{\ind_{(w,q)=1}}{\ph(q)}\right).
\]
We work with moduli in a dyad
\begin{equation}\label{eq:qrange}
     \tfrac12\sqrt x\, L^{-B_1}\le Q\le x^{1/2+\theta_0},
                  \qquad q\sim Q,\quad (q,a)=1,
\end{equation}
where $B_1$ is fixed. Call a discrepancy negligible if
the sum of its absolute values over these moduli is
$\ll xL^{-A}$ for each fixed $A>0$, uniformly in the
common endpoint $y$. Constants can depend on $A,B_1,a,\delta$.
The lower part of the range for primes will follow directly
from Bombieri--Vinogradov. We can bound the sum on a subset
of a dyad by that on the whole dyad.

\subsect{Rough factors and boundaries}
On $w\le2x$ the convolution logarithm of $\ind_{\{1\}}+H$ is
\begin{equation}\label{eq:primeid}
             \sum_{j=1}^6\frac{(-1)^{j-1}}j H^{*j},
\end{equation}
since $z^7>2x$ for sufficiently large $x$. By the Euler
product, its value is $1/r$ at $p^r$ for $p>z$ prime
and zero otherwise. On our interval it differs from the
prime indicator only on large prime powers of exponent at
least two. Even all multiples of squares $p^2$ with $p>z$
have count $\ll x/z$. They have negligible discrepancy
with any fixed divisor weight, since each $w$ costs at most
\begin{equation}\label{eq:pointcost}
             \tau(|w-a|)+\sum_{q\le x}1/\ph(q)\le x^{o(1)}.
\end{equation}
Here $w\ne a$ for large $x$.

The $j$ factors in \eqref{eq:primeid} are ordered. We impose
a bounded number of inequalities on their monomials, including
the total product and an order by size when desired. Break the
variables into dyads and then intervals of ratio $1+L^{-B}$,
taking $B$ sufficiently large. Boundary boxes contribute
$O(xL^{-B+O(1)})$ tuples in total, since for each boundary
one coordinate with nonzero exponent is confined to a
relative interval of length $O(L^{-B})$ after fixing the others.
Every length scale is at least a fixed power of $x$.
If $T_0$ tuples of product $w\asymp x$ are removed with
divisor-bounded multiplicity, the cost is
\begin{equation}\label{eq:lossbox}
                       \ll \sqrt{xT_0} L^{O(1)}
\end{equation}
by Cauchy's inequality on the tuples in \eqref{eq:pointcost}
and the fixed moments of the divisor function, using Cauchy
again for multiplicities and shifted factors. This proves
negligibility for sufficiently large $B$ at any desired
precision. The remaining boxes number $L^{O_B(1)}$, so we
can ask for greater precision on each of them.

\subsect{Siegel--Walfisz on a group of factors}
On any retained box, grouping a nonempty collection of
coordinates yields a sequence $c(n)$ of bounded multiplicity,
since the integers have only boundedly many prime factors.
On any covering dyad of
scale $N$ we have \eqref{eq:sw} with $B=1$.
Indeed write one
factor as $pv$ with $p=P^-(pv)>z$, so $p\le P^-(v)$.
Fixing $v$ and all other coordinates leaves an interval
of primes. If the remaining product is not coprime to $hd$
then both terms vanish. Otherwise for $d$ up to any fixed
power of $\log N$ apply Siegel--Walfisz for primes
\cite[Corollary~5.29]{IK}, excluding primes dividing $h$
at cost at most $\tau(h)$ per choice. Those remaining
products have bounded multiplicity and size $O(N/z)$,
and their reciprocal sum costs at most a logarithm. All
prime scales are polynomial in $N$. For larger $d$ use
bounded multiplicity and $1/\ph(d)\ll d^{-1/2}$.
This proves \eqref{eq:sw} with a sufficiently high threshold
between the cases.
\subsect{Lowering the sifting limit in a coordinate}
We can replace any selected $H$ factors by $\ind_{P^-\ge z_0}$
on their intervals at negligible discrepancy. Change them
one at a time. In the difference write the changed factor
as $pv$ with
\[
              z_0\le p\le z,\qquad p\le P^-(v),
                       \qquad p\ \text{prime}.
\]
It was on an interval above $z$, so this is exact.
On each dyad $p\sim N$ subdivide $p$ alone with ratio
$1+L^{-B'}$ to separate $p\le P^-(v)$ and membership
of $pv$ in the given interval. At fixed $v$ and other
coordinates the ambiguous endpoints cost $O(N L^{-B'}+1)$
integers, since the restrictions on $p$ give an interval.
The number of possible remaining tuples is
$\ll(x/N)L^{O(1)}$ per dyad. As $N\gg z_0$, the cost is
negligible by \eqref{eq:lossbox} for $B'$ sufficiently large.

Group $v$ and the remaining factors into a single
divisor-bounded sequence on a bounded number of dyads.
The other sequence is the indicator of primes on a subinterval
of $(N,2N]$. It satisfies \eqref{eq:sw} at scale $N$
by the same argument with $\log N$ throughout, also for
$N\gg z_0$ below a fixed power of $x$. Apply Fouvry and
Radziwi\l\l{} \cite[Proposition~8.1(iii), (57)]{FR} to these
two sequences with product of dyadic scales $X'\asymp x$.
For example, their loss parameter can be $10^{-4}$. Indeed
\[
 \exp((\log X')^{10^{-4}})\le N\le (X')^{101/630-10^{-4}},
 \qquad Q\le (X')^{53/105-10^{-4}},
\]
and the residue is fixed. The divisor majorants can be taken
to be fixed higher divisor functions by counting the factorizations.
The replacement follows on summing the boxes.

\subsect{Three estimates away from the centre}
Take logarithms to base $x$ of the factors of a tuple in
a retained box. The corresponding dyadic scales agree up to
bounded factors, which can be absorbed in all the strict
margins below. Write $\theta=\log_x Q$. Group the factors
into three nonempty blocks of scales $K,L',M'$ and exponents
$k,l,m'$. Write $s'=k+l$. We only use the following tests
if $s'>1/2+\delta$. The gap from $\theta$ is then at least
$\delta-\theta_0$, up to $O(1/\log x)$, and
$K L'M'\asymp x$. Each test implies negligible discrepancy.
\begin{enumerate}
\item[(i)] If $s'\le0.565$ and $k,l\ge0.16$, take
$k\ge l$ by exchange and use \cite[Lemma~8.6]{MayI}.
We have $L'\le K\le(KL')^{3/4}$, arranging the lengths
in that order, since $l>s'/4$ with room to spare.
Also $s'<4/7$ and $\theta<127/224$ with fixed margins.
\item[(ii)] If $l$ is a single coordinate and
\[
             3k-l+\theta<0.99,\qquad k-l+2\theta<0.99,
\]
lower its sifting limit and apply \cite[Lemma~8.5]{MayI},
from \cite[Theorem~5*]{BFII}. The other two blocks may keep
their original coefficients.
\item[(iii)] If
\[
  k+\theta<0.97,\quad s'+\theta/7<0.68,\quad
                       s'+3l+\theta<1.77 ,
\]
use \cite[Proposition~8.3]{MayI}, since $0.68<153/224$
and $1.77<57/32$.
\end{enumerate}
In (i) and (iii) both blocks are supported on integers with
least prime exceeding $z_0$, and \eqref{eq:sw} holds by
the preceding argument. All three tests admit a sufficiently
small fixed loss in the exponents. For the lower bound on
$Q$ in (iii), take the requested logarithmic saving larger
than $B_1+2$ as well. This works since $B_1$ is fixed in
\eqref{eq:qrange}.

\subsect{One partition suffices}
Order the logarithms to base $x$ of the actual factors as
$t_1\ge\cdots\ge t_j$. Thus $t_j>0.16$ and
$1\le\Sigma=\sum_i t_i\le1+\log_x2$. A partition is
central if both sums lie in $[1/2-\delta,1/2+\delta]$.
If it fails, one side has sum $>1/2+\delta$.

For one or two factors, or for three with $t_1\le0.41$,
we use Lemma~\ref{lem:intervals} in Appendix~\ref{sec:intervals}. For three with
$t_1>0.41$, take $k=t_3,l=t_1$. Then $t_3\le0.295+o(1)$ and
$t_1+t_3\ge(\Sigma+t_3)/2\ge0.58$ since $t_2\le t_1$.
Thus (ii) applies.

For four factors use the partition
$(t_1,t_4)\mid(t_2,t_3)$. Since
$t_2+t_3\le 2(\Sigma-t_4)/3\le0.56+o(1)$,
a sum above $0.565$ must be $t_1+t_4$.
In this case $t_4\le(\Sigma-0.565)/2$ and $t_1>0.347$ for
large $x$. Test (ii) applies with $k=t_4,l=t_1$.
If the larger sum is in $(0.5+\delta,0.565]$, use (i).

For five use $(t_1,t_2)\mid(t_3,t_4,t_5)$. The first side
has sum at most $0.52+o(1)$ so (i) applies if this sum
exceeds $1/2+\delta$. If the second sum exceeds this
threshold, take $k=t_3+t_4,l=t_5$. We have
$s'\le0.6+o(1)$, $l\le0.2+o(1)$ and
$k\le0.44+o(1)$, giving (iii).

For six, take $(t_1,t_2,t_3)\mid(t_4,t_5,t_6)$. Each triple
sums to at most $0.52+o(1)$. If necessary apply (i) to the
larger side with two factors grouped against one.
Thus only central partitions into groups of at least two
factors each remain. All comparisons just used are among
the allowed monomial cuts.

\subsect{Applying the central estimate}
Fix a retained box and a
partition. In one group let $u$ be one coordinate and $v$
the product of all remaining coordinates of that group.
Let $n$ be the product of the other group. The resulting
coefficients are bounded, are independent of $q$ and meet
\eqref{eq:sw}. We can use covering dyads for $u,v,n$,
cutting into a bounded number of pieces if needed.
With $M=UV$, $Y=\sqrt x$ we have
\[
  MN\asymp Y^2,\qquad
  x^{1/2-\delta}\ll M,N\ll x^{1/2+\delta},\qquad
                      \min(U,V)\gg x^{0.16}.
\]
Thus $\min(U,V)\ge M^{1/5}$, and $M,N,Q$ satisfy
\eqref{eq:room} since $2\theta_0<2\delta=12\eta/5$.
Apply Corollary~\ref{cor:sw} to obtain negligible discrepancy
for this box. Summing the boxes, applying
Lemma~\ref{lem:intervals} and the three tests above, then using \eqref{eq:primeid},
gives negligible discrepancy for the prime indicator.

\subsect{Endpoints}
For the primes, replacing the coprime average by the count of
all primes on the interval divided by $\ph(q)$ costs at most
$\tau(q)/\ph(q)$ at each modulus. Sum the dyads
\eqref{eq:qrange} and apply Bombieri--Vinogradov
\cite[Theorem~17.1]{IK} for $q\le\sqrt x L^{-B_1}$,
taking $B_1$ sufficiently large. This proves the required
estimate on $(x,y]$, $x\le y\le2x$, with a common $y$,
for $q\le x^{1/2+\theta_0}$.

For the maximum on this interval take a grid with mesh at most
$xL^{-B_3}$ and $O(L^{B_3})$ points. Sum the preceding
estimates with precision increased by $B_3+2$. Between grid
points use monotonicity of both counts. For each modulus the
maximum costs at most one extra $(1+xL^{-B_3})/\ph(q)$,
bounding the increase of the reference on any grid interval.
Take $B_3>A+3$.

For \eqref{eq:bv} discard the
initial range up to $xL^{-A-5}$ by counting all integers
in a progression and using $\sum_{q\le x}1/\ph(q)\ll L$.
For the remaining dyads with left endpoint $t$ we have
$x^{1/2+\eta}\le t^{1/2+\theta_0}$ for sufficiently large
$x$. Summing their estimates proves \eqref{eq:bv}.
Partial summation gives the log-weighted prime version
with the same $\eta$. Prime powers of exponent at least
two cost $\ll x^{1/2+o(1)}$ in total by \eqref{eq:pointcost}
and the divisor bound, apart from the possibility that the
prime power equals $a$, costing $O_a(x^{1/2+\eta})$.
The prime number theorem with its classical error term
and the sum of $1/\ph(q)$ give the asserted formula for
$\psi$.

\appendix
\section{Large conductors or large Mellin frequencies}\label{sec:cubes}

We give the estimate used in Section~\ref{sec:uniformity},
adapting \cite[Lemma~5.1]{Column}. Take $P_0$ as in
Proposition~\ref{prop:model}. The variable $X$ is the
length of the convolution.

\begin{lem}\label{lem:high}
Let $j=3$ and $1\le Z\le T$. Under
\eqref{eq:modelrange} and \eqref{eq:mass}, restrict
\eqref{eq:mellin} to any measurable subset of the parameters
with $\max(d,|t|)\ge Z$. The resulting function $G_{\rm high}$
satisfies
\begin{equation}\label{eq:high}
       \norm{G_{\rm high}}_{\Gowers^j(\F_{P_0})}
           \ll X^{o(1)} Z^{-\delta_j}
\end{equation}
with $\delta_j=1/(48D(D-1)^2(j+1))$, $D=2^j$.
\end{lem}

\subsect{Two elementary cube bounds}
Write $L_\omega=x+\omega\cdot h$ and
$b_j=1/(6D(D-1))$. For any primitive character
$\chi\bmod d$ we have
\begin{equation}\label{eq:local}
              \norm{\chi}_{\Gowers^j(\Z/d\Z)}\ll_j d^{-b_j+o(1)} .
\end{equation}
See \cite[Appendix B]{Pei} for sharper estimates. We include
a proof of the required saving. By the Chinese remainder
theorem it suffices to treat $d=p^e$ with a constant depending
only on $j$ at each prime. When $e=1$, outside a proportion
$O_j(1/p)$ of the $h$ the translations $\omega\cdot h$ are
distinct. The rational function
$\prod_\omega L_\omega^{(-1)^{|\omega|}}$ then has a simple
zero. Replace each denominator factor by its power of exponent
$\operatorname{ord}(\chi)-1$. The resulting polynomial has
a simple root and at most $D$ distinct roots, so the Weil bound
\cite[Theorem~5.41]{LN} gives
$O_j(p^{-1/2})$ for the average over $x$.

For $e\ge2$ put $k=\lfloor e/2\rfloor$. On the subgroup
$1+p^{e-k}y$, $\chi$ equals $e_{p^k}(u y)$ with $p\nmid u$,
since the composition law on $y$ is additive and primitivity
requires nontriviality on $1+p^{e-1}\Z$. This also works for
$p=2$. Restrict to unit values of all $L_\omega$. Averaging
the shift $x\mapsto x+p^{e-k}z$ forces
\[
 P_h(x)=\sum_\omega(-1)^{|\omega|}
               \prod_{\nu\ne\omega} L_\nu \equiv 0\bmod p^k.
\]
The coefficient of $x^{D-1-j}$ is $j!\prod_i h_i$.
Indeed in the expansion of $\sum_\omega(-1)^{|\omega|}/L_\omega$
at infinity all moments below order $j$ vanish by finite
differencing. At order $j$ the only surviving monomial uses all
the $h_i$. This is an integral identity even after specialization
to repeated translates.

Except for a proportion $O_j(p^{-e/(6j)})$ of the $h$,
the valuation of this coefficient is less than $e/6$,
by counting large valuations of any one $h_i$ and using
$p^{v_p(j!)}\le j!$. For such $h$ remove the content at
$p$, of valuation $v<e/6$. The resulting polynomial is primitive
at $p$ of degree at most $D-1$. Its roots modulo $p^{k-v}$
occupy at most $D-1$ classes modulo
$p^w$, $w=\lceil(k-v)/(D-1)\rceil$. Otherwise interpolate
on $D$ roots distinct modulo $p^w$. Each Lagrange denominator
has valuation $\le(D-1)(w-1)<k-v$, making every coefficient
divisible by $p$. This contradiction bounds the density by
$(D-1)p^{-w}$. Now $k-v\ge e/6$, and taking the $D$th root
proves \eqref{eq:local}, since $O_j(1)$ per prime costs $d^{o(1)}$.

For $g=(b',d)$ we also have
\begin{equation}\label{eq:step}
 \norm{\chi(v+b'\,\cdot)}_{\Gowers^j(\Z/d\Z)}
     \le g^{(j+1)/D}\norm{\chi}_{\Gowers^j(\Z/d\Z)} .
\end{equation}
Its $D$th power is the cube average conditional on $x\equiv v\bmod g$
and $g\mid h_i$ for all $i$. The numerator is the cube of
$\chi\,\ind_{v\bmod g}$, bounded by the unrestricted norm
to the $D$th power since the indicator has Fourier $\ell^1$
norm one. The conditioning probability is $g^{-j-1}$.
These norms are unchanged upon lifting to a multiple of the
period.

For the real place put $f_t(v)=\Psi(v)e(t\log v)$ on $v>0$,
extended by zero. Use the integral in \eqref{eq:gowers} with
Lebesgue measure to define the norm on $\R$. We have
\begin{equation}\label{eq:real}
             \norm{f_t}_{\Gowers^j(\R)}
                       \ll_j (1+|t|)^{-b'_j}
\end{equation}
with $b'_j=1/(2jD)$. For $|t|\ge2$ discard the region
$\min_i|h_i|\le |t|^{-1/(2j)}$, of volume $O_j(|t|^{-1/(2j)})$
on the support. On the interval in $x$ where every $L_\omega$
is in $[1/2,5]$, the derivative of the phase without $t$ is
\[
 \sum_\omega\frac{(-1)^{|\omega|}}{x+\omega\cdot h}
       =j!\left(\prod_i h_i\right)
             \int_{[0,1]^j}(x+u\cdot h)^{-j-1}\,\dd u.
\]
It is monotone and has modulus $\gg_j\prod_i|h_i|$. The first
derivative test with a weight of bounded variation gives
$O_j(|t|^{-1/2})$ on the retained region before taking the
$D$th root.
\subsect{Keeping the density of the divisibilities}
Expand the $D$th power on the left of \eqref{eq:high},
fixing the parameters at each vertex. There is no wrap-around
in a contributing cube. In fact $x$ and each difference between
adjacent vertices have representatives in $[-5X,5X]$,
and all the resulting forms have modulus $<P_0/2$.
The integer factors have a common period
$P=\prod_\omega l_\omega d_\omega\le R^D$. Write
\[
  F_\omega(y)=\ind_{l_\omega\mid y}\chi_\omega(y/l_\omega),
  \quad C_*=\E_{x,h\bmod P}\prod_\omega
                   \cc^{|\omega|}F_\omega(L_\omega),\quad
  \rho(\mathbf l)=\E_{x,h\bmod P}\prod_\omega\ind_{l_\omega\mid L_\omega}.
\]
Define $F_\omega$ to be zero off the indicated multiples.
Then $|C_*|\le\rho(\mathbf l)$, and $\rho$ is independent of
the conductors. Separating residues modulo $P$ and taking
Riemann sums gives, up to a constant phase and before
multiplication by the coefficients,
\begin{equation}\label{eq:cubeseparate}
  (X/P_0)^{j+1} C_*
  \int_{\R^{j+1}}\prod_\omega\cc^{|\omega|}f_{t_\omega}(L_\omega)
                      \,\dd x\,\dd h
            + O_j(P(1+T)/X).
\end{equation}
The real support lies in a fixed box and the first derivatives
are $O_j(1+T)$. The total error after \eqref{eq:mass} is
$\les X^{-1} R^{2D}(1+T)$, acceptable by \eqref{eq:modelrange}.

For estimates of $\rho$ take a common period divisible by
all integers up to $R$. Write $\tau_R(y)=\sum_{l\le R}\ind_{l\mid y}$.
For every fixed integer $k\ge1$,
\[
 \E_y \tau_R(y)^k
  \le \prod_{p\le R}\left(1+\sum_{v\ge1}(v+1)^k p^{-v}\right)
  \ll_k(\log(2R))^{O_k(1)},
\]
where the product is over primes. This follows by expanding
in reciprocals of least common multiples.
By Hölder's inequality $\sum_{\mathbf l}\rho(\mathbf l)\les1$.
If $|t_0|\ge Z$, use \eqref{eq:real} on the origin and
Gowers--Cauchy--Schwarz on the real integral, in which
the other functions have bounded norms. Together with
\eqref{eq:mass} this gives the saving.

Otherwise $d_0\ge Z$. Fix a residue class of $(x,h)$ modulo
$P_*=\prod_\omega l_\omega$ satisfying all divisibilities,
and write $(x,h)=(x_0,h_0)+P_*(z,k)$. The conditional
average is a mixed cube on $\Z/(P/P_*)\Z$. The factor at
the origin is
\[
                 \chi_0(x_0/l_0+b'z),\qquad
                  b'=\prod_{\omega\ne0} l_\omega.
\]
Every other factor is a $1$-bounded function of $z+\omega\cdot k$.
By Gowers--Cauchy--Schwarz, \eqref{eq:local} and \eqref{eq:step},
\[
 |C_*|\ll_j \rho(\mathbf l)\,(d_0,b')^{(j+1)/D}d_0^{-b_j+o(1)} .
\]
Choose $\zeta=1/(24(D-1)(j+1))$, so that
$\zeta(j+1)/D=b_j/4$.
For $(d_0,b')\le Z^\zeta$ we can sum this estimate directly.

\subsect{When the common divisor is large}
Keep $l_0,d_0,\chi_0,t_0$ fixed. If $(d_0,b')>Z^\zeta$,
then $(d_0,l_\omega)>Z^{\zeta/(D-1)}=:Z_1$ for some
$\omega\ne0$. Some divisor of $d_0$ exceeding $Z_1$ must
divide $L_\omega$. Conditional on $l_0\mid x$, each such
$L_\omega$ is uniform because one increment has coefficient
one. The probability of the union of these events is at most
$(D-1)\tau(d_0)/Z_1$. Under the same conditioning the product
$\prod_{\omega\ne0}\tau_R(L_\omega)$ has second moment
$\le X^{o(1)}$ by Hölder. Cauchy's inequality therefore gives
\[
  \sum_{\substack{(l_\omega)_{\omega\ne0}\\(d_0,b')>Z^\zeta}}
       \rho(\mathbf l)\les l_0^{-1}Z_1^{-1/2}.
\]
This bound is uniform in the fixed conductor. Use
\eqref{eq:mass} at the other vertices first, then at the
origin, and finally sum $1/l_0$. The three savings in the
$D$th power have exponents
\[
 b'_j,\qquad 3b_j/4,\qquad \frac{\zeta}{2(D-1)}=D\delta_j
\]
in $Z$. The last is the smallest, and the error in
\eqref{eq:cubeseparate} is admissible even for $Z=T$.
This proves Lemma~\ref{lem:high}.
The absence of $l_0$ from the product defining $b'$ is
essential to the conditional argument.

\section{The estimates with at most three intervals}\label{sec:intervals}

\begin{lem}\label{lem:intervals}
On each box of Section~\ref{sec:primes}, one or two
factors of $H$ have negligible discrepancy. The same holds
for three if all three scales are $\ll x^{0.41}$.
\end{lem}

\begin{proof}
We use the rank-three correlation method of
\cite[Section~20]{MayI} and the composite-modulus treatment
in \cite[Section~3]{ClaudeI}, as in \cite[Section~7]{Profiles}.
Here simple losses for small bad parts suffice.

Lower all sifting limits as in Section~\ref{sec:primes}.
For $j\le3$ expand the $j$ resulting indicators by
inclusion-exclusion, retaining only divisors $d_i\le x^{10^{-6}}$
made up of primes below $z_0$. With $\vartheta=1/\log z_0$,
the sum of reciprocals of discarded divisors in one coordinate is
\[
  \le \exp(-10^{-6}(\log L)^3)
                   \prod_{p<z_0}(1+p^{\vartheta-1})
       \ll \exp(-10^{-6}(\log L)^3)L^{O(1)} .
\]
This follows from Mertens' estimate. Counting multiples also
for the other divisors costs only powers of $L$, and
\eqref{eq:lossbox} applies with the extra divisor multiplicities.
In the retained terms divide the intervals by the $d_i$
and use the class $b=a\ov{\prod_i d_i}\bmod q$.
If some $d_i$ is not invertible, both counts vanish.

One interval costs $O(1+\tau(q)/\ph(q))$ per modulus,
by counting and Möbius inversion. For two intervals completion
gives $O(q^{1/2+o(1)})$ by the Weil bound for Kloosterman
sums \cite[Corollary~11.12]{IK}. Indeed the terms with a
zero frequency cancel. The nonzero ones are bounded in total by
a constant times
\[
  \sum_{1\le h,k\le q}
     \frac{\tau(q)\sqrt q\,(h,k,q)^{1/2}
                     +(h,q)(k,q)/\ph(q)}{hk}
                  \ll q^{1/2+o(1)}.
\]
Both bounds allow the required summations over divisors and
moduli.

\subsect{Three intervals}
Write $q=fr$ where $f$ is the product of the exact prime
powers of exponent at least two in $q$, so $r$ is squarefree
and $(r,f)=1$. Omit $f>x^{0.001}$ before the sieve expansion.
There are $O(Qx^{-0.0005})$ such moduli, since the reciprocal
sum over powerful integers $f>F$ is $O(F^{-1/2})$ by writing
$f=u^2v^3$. Their cost per modulus is $\les x/Q$ by
the divisor bound for the product of the original intervals.

Let $T_1\le T_2\le T_3$ be the divided scales. We have
$T_3\ll x^{0.41}$ and $T_1T_2\ll x^{2/3}$.
For $h\bmod q$ let $G_i(h)$ be the sum of $e_q(-hn)$
on the divided interval. Set
\[
  F_q(\mathbf h;b)=\sum_{\substack{b_1,b_2,b_3\bmod q\\
                       b_1b_2b_3\equiv b\bmod q}}
               e_q(\mathbf h\cdot\mathbf b),\qquad
  \Kl_3(t;m)=m^{-1} F_m((1,1,1);t).
\]
Fourier inversion gives the discrepancy as
\begin{equation}\label{eq:kl3}
 q^{-3}\sum_{\mathbf h\bmod q}\prod_i G_i(h_i)
            \left(F_q(\mathbf h;b)-\frac{\prod_i \mathfrak c_q(h_i)}{\ph(q)}\right).
\end{equation}
The bracket vanishes if some $h_i=0$. Otherwise the Ramanujan
term costs $\les q^{-1}$ using $|\mathfrak c_q(h)|\le(h,q)$ and
$|G_i(h)|\ll q/|h|$ on centred representatives.
Fix signs and dyads $|h_i|\sim H_i$, allowing $H_i=1/2$.
Put $B_i=\min(T_i,q/H_i)$, $\zeta_i=H_iB_i/q$.
Then $|G_i(h_i)|\ll B_i$ and $\zeta_i\le1$.

For each prime of $r$ prescribe which $h_i$ vanish modulo
that prime. There are $\les1$ patterns. Let $D$ be the
product of the primes with at least one vanishing index,
$d_i'$ the product for index $i$, and $g$ the product
for all three indices simultaneously. At $p\mid D$ the local
factor for one, two or three vanishing indices is respectively
$1,-(p-1),(p-1)^2$, by summing the remaining units.
At $m=r/D$ the factor is
$m\Kl_3(b\ov{(fD)^3}h_1h_2h_3;m)$ by the Chinese remainder
theorem. By \cite[Lemma~20.1]{MayI} and $|F_f|\le f^2$,
\[
                 |F_q(\mathbf h;b)|\les qfg .
\]
Counting multiples of $d_i'$ and using $g/\prod_i d_i'\le 1/D$
gives a contribution $\les q f D^{-1}\prod_i\zeta_i$
to \eqref{eq:kl3}. This is $\les q x^{-0.009}$ if $D>x^{0.01}$.
\subsect{Correlation on the squarefree part}
Otherwise $m\ge x^{0.488}$ for large $x$. Fix $h_3\bmod f$
so that the remaining factor at $f$ depends only on
$h_1,h_2$. Put $J=H_1H_2$, $Z=H_3$. Group by
$l=|h_1h_2|$ and $k=|h_3|$. Absorb the divisibility
conditions, the normalized local factors and $G_i/B_i$
into the coefficients. We need the bound
\begin{align}
  &\sum_{\substack{J<l\le4J,\ k\sim Z\\(lk,m)=1}}
           A_l C_k \Kl_3(tlk;m)\notag\\
  &\hspace{25mm}\les JZ
          \left(Z^{-1/2}+m^{1/4}/\sqrt J+m^{-1/4}\right),
          \label{eq:corr}
\end{align}
where $|A_l|\ll\tau(l)$, $|C_k|\ll1$ and $(t,m)=1$.
For $J<2$ this follows from the pointwise bound. Otherwise
apply Cauchy's inequality in $l$. Keep $(l,m)=1$ in the
second factor, majorize the interval by two nonnegative
smooth cutoffs of scales $J,2J$ and expand. The square of
the left side is
\[
 \les J\left(JZ+(1+J/m)\sqrt m
           \sum_{\substack{k,k'\sim Z\\k\ne k'}}(k-k',m)^{1/2}\right)
\]
by \cite[Lemma~20.2]{MayI} with $s=m,r_1=r_2=1$
(see \cite[Corollary~6.26]{Polymath}), using the pointwise
bound on the diagonal. Counting nonzero differences divisible
by each divisor of $m$ bounds the last sum by $Z^2 x^{o(1)}$.
This proves \eqref{eq:corr}.

Return to \eqref{eq:kl3} and sum over at most $f$ classes.
Since $\zeta_i/\sqrt{H_i}\le\sqrt{T_i/q}$, the bound is
\[
 \les q f^2 g\left(\sqrt{T_3/q}+\sqrt{T_1T_2}\,q^{-3/4}
                       +m^{-1/4}\right)\ll q x^{-0.028},
\]
using $f^2g\le x^{0.012}$ and $q\ge x^{1/2-o(1)}$.
Thus the total per divided box and modulus is
$O(q x^{-0.008})$. Summing over the moduli and the three
divisors costs in total
$O(Q^2 x^{3\cdot10^{-6}-0.008})$, which saves a power by
\eqref{eq:qrange}.
\end{proof}

\subsect{Acknowledgement}
I thank Runbo Li for suggesting that I study balanced bilinear
sums in a fixed residue class beyond the square-root level,
without restrictions on the factorization of the modulus,
and for pointing out the significance of the case of products
of primes. I also thank him for finding and correcting the
multiplicity error in the amplification argument
\cite[Lemma~4.3]{LiFixed} and for his quantitative analysis
of the argument. I am indebted to Zhaochen Pei for the
bilinear uniformity method, in particular the connection
between polynomial cubes and rational approximation,
and to Nempnett Thrubwell for the use of controlled changes
of basis on lattices associated to lines modulo a prime.

\Needspace{10\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical investigation, proofs, writing, literature search,
programming and internal reviews. No part is claimed to have
been verified and understood by a human. The file
\texttt{Complements.lean} checks selected algebraic identities,
including the separation of two inverses and the two
unimodular completions (Lean 4.35.0). The Python program
\texttt{complements\_checks.py} tests finite examples, checks the
projected means by cyclotomic division and recomputes
inequalities between exponents. The analytic
estimates and the prime distribution theorem are outside the
scope of both files.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10.5pt}{13pt}\selectfont

\endgroup

\end{document}